\documentclass[12pt]{article}
\usepackage[a4paper,margin=31mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype,xcolor}
\definecolor{ink}{RGB}{22,66,94}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Tensor isomorphism over all finite extensions with a fixed number of slices},
pdfauthor={},pdfsubject={Geometric connected components and deterministic comparison}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\newcommand{\kk}{\overline{k}}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathbb A}
\newcommand{\N}{\mathbb N_{>0}}
\newcommand{\PP}{\mathbb P}
\newcommand{\G}{\mathrm{GL}}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cT}{\mathcal T}
\newcommand{\cP}{\mathcal P}

\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\adj}{\operatorname{adj}}

\newcommand{\id}{\mathrm{id}}

\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\piz}{\pi_0}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\stacks}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{#1}}

\numberwithin{equation}{section}
\begin{document}
\begin{center}
{\Large\bfseries Tensor isomorphism over all finite extensions\\[3pt]
with a fixed number of slices\par}
\end{center}
\begin{abstract}
Given two lists of $m$ rectangular matrices over $\F_q$, for which $j$ do they become equivalent over $\F_{q^j}$ under simultaneous row, column and slice changes?
For fixed $m$ we compute the entire answer deterministically in time polynomial in both matrix dimensions and $\log q$. The algorithm returns the cycle counts of Frobenius on the geometric connected components of the transporter. A cycle of length $e$ contributes all multiples of $e$. Conversely, over every finite field, every finite union of such sets occurs for a pair of tensors, with the format allowed to depend on the union. We determine sharp size bounds for two families of these realizations. A comparison witness in the construction also recovers roots of split polynomials. Two slices suffice for every union of two sets of multiples over suitable finite fields.

The algorithm replaces the two large basis changes by rank tests on spaces of homomorphisms. It then computes the finite \'etale algebra of connected components of an affine scheme in $m^2+2$ coordinates. We give a separate algorithm for this algebra in fixed ambient dimension, including nonreduced and nonequidimensional inputs. Its two characteristic ranges use bounded Frobenius powers and ordinary derivatives, respectively. By computing induced maps on these algebras, we obtain the finite component group with its multiplication and its action on transporter components. No polynomial factorization or construction of a rational transporter is required.
\end{abstract}
\setcounter{tocdepth}{1}
\begingroup
\small
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.1em}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{The extension problem}\label{sec:intro}

Consider the following two products of fields over $k=\F_q$:
\[
  \F_{q^6}\times k^6,\qquad
  (\F_{q^3})^2\times(\F_{q^2})^3 .
\]
They are different over $k$. After a quadratic extension both have two degree-three factors and six degree-one factors. After a cubic extension both have three degree-two factors and six degree-one factors. The same pattern occurs for two lists of eleven $12\times12$ matrices. For each product, take the multiplication operators of a basis of its trace-zero hyperplane. We will prove that the lists are equivalent exactly over extensions of even degree or degree divisible by three. Thus the smallest successful degree alone can lose information.

Write $k_j=\F_{q^j}$ in a fixed algebraic closure $\kk$ and let $F$ act on geometric points by raising coordinates to the $q$th power. Let $S=(S_1,\ldots,S_m)$ and $T=(T_1,\ldots,T_m)$ be lists of maps $k^b\to k^a$. Put
\[
 (P S)_i=\sum_{\ell=1}^m P_{i\ell} S_\ell .
\]
Our transporter $\cT=\cT(S,T)$ consists of triples
$(A,B,P)\in\G_a\times\G_b\times\G_m$ satisfying
\begin{equation}\label{eq:action}
         A(P S)_i=T_iB\qquad(1\le i\le m).
\end{equation}
This is ordinary tensor isomorphism, in the convention where the second large space is dualized. Modes are ordered. Define
\[
  \cD(S,T)=\{j\in\N\mid \cT(k_j)\ne\varnothing\}.
\]
Write $\cP$ for the geometric image of $\cT$ in $\G_m$, endowed with reduced structure. By a component we always mean a \emph{geometric connected} component unless otherwise stated.

\begin{thm}[Comparison over all extensions]\label{th:main}
Fix $m\ge1$. There is a deterministic algorithm on dense input over an explicitly presented finite field that computes the number $c_e$ of cycles of each length $e$ on the components of $\cT$ under $F$. The answers are the same for $\cP$. The bit cost and $\sum_e e c_e$ are bounded by a polynomial in $a+b+1$ and $\log q$ depending on $m$. Moreover,
\begin{equation}\label{eq:profile}
     \cD(S,T)=\bigcup_{c_e>0}e\N .
\end{equation}
The algorithm requires no promise on the endomorphisms or linear independence of the slices.
\end{thm}

The field presentation consists of a prime $p$ in binary and a monic irreducible polynomial over $\F_p$, with the usual power-basis arithmetic. We assume valid inputs. Costs count bit operations, so an enumeration of $\G_m(k)$ would exceed the budget even at fixed $m$. The dependence on $m$ in our construction is substantial. We give a decision and counting result for components. Finding an element of $\cT(k)$ and imposing simultaneous determinant conditions on $A,B$ are separate problems.

\begin{thm}[Realization]\label{th:realization}
Over any given finite field the sets $\cD(S,T)$, as the finite format varies, are precisely the finite unions of sets of positive multiples, including the empty union. For prescribed $e_1,\ldots,e_t>1$ with $t\ge1$ one may take $a=b=n$, $m=n-1$ and
\[
             n\le\max\left(3,2^{t-1}\prod_{i=1}^t e_i\right).
\]
\end{thm}

There is also a general computational statement behind Theorem~\ref{th:main}. For an affine scheme $X=\Spec R$ of finite type over $k$, let $\cC(X)$ denote the $k$-subalgebra of $R$ which over $\kk$ is spanned by the idempotents of the components. Section~\ref{sec:algebra} establishes its existence and proves the following.
\begin{thm}[Component algebra]\label{th:algebra}
Fix $h\ge1$. From $s$ equations of degree at most $d$ in $\A^h_k$ defining $X$, one can compute a basis of $\cC(X)$ by polynomial representatives, its multiplication table and all Frobenius cycle counts deterministically in $\operatorname{poly}_h(1+s,1+d,\log q)$ bit operations. The zero ring is allowed. The algorithm uses the given ideal, even in the presence of nilpotents or components of unequal dimension.
\end{thm}

\subsection{Context and distinctions}

Tensor isomorphism encompasses a range of equivalence problems under polynomial reductions \cite{GQ}. Here a small mode permits a parameter space of fixed dimension. Results on random inputs in other formats \cite{LLQTW} and reductions that change the number of slices have different hypotheses. For a \emph{specified} $P$, the remaining test is a module isomorphism problem. Chistov, Ivanyos and Karpinski \cite{CIK} give deterministic polynomial-time algorithms for this task. Qiao and Sun \cite{QS} study canonical forms for matrix tuples under the left-right and conjugation actions. An algorithm for any one specified tuple does not by itself describe how the answer varies with $P$.

We need formulas of polynomial degree that specialize correctly even when an entire choice of pivots vanishes. We use the categorical radical \cite{Krause} to obtain a bilinear rank test, then compress the defining matrices using formal variables. The latter is related to the folded Wronskian constructions in \cite[Construction 2.7]{FG}. The test uses coefficients over the original field. This choice avoids a field-size assumption on any specialization.

Kayal \cite[Theorem 6.1.1]{Kayal} gives deterministic polynomial-time feasibility for polynomial systems in a fixed number of variables over finite fields. This is important context for base-field decision. Our output includes the permutation data over all extensions and the component algebra itself. Also, the auxiliary system we use can fail to have a point over a field where the intended transporter has a point. Its role is to preserve components. B\"urgisser and Scheiblechner \cite{BS} use differential forms to count components of complex varieties in parallel polynomial time. In characteristic $p$, even on the affine line, the polynomial $x^p$ has zero differential. We use a quantitative separation of characteristics and keep track of the original ideal through the nilpotent thickening.

Coprime extension degrees already occur for isomorphisms of curves \cite{GGHZ}. Section~\ref{sec:realize} gives a tensor construction in which the whole set of successful degrees can be read off from finite permutations. The result is about the possible sets of degrees, without fixing the number of slices in advance. It does not prescribe arbitrary cycle counts for a transporter.

Sections~\ref{sec:descent}--\ref{sec:compress} first reduce the comparison theorem to Theorem~\ref{th:algebra}. Sections~\ref{sec:algebra}--\ref{sec:count} prove that theorem. Section~\ref{sec:variants} gives variants for diagrams of linear maps and a second decision test. Sections~\ref{sec:realize}--\ref{sec:search} prove the converse, determine sizes in the permutation construction and treat witnesses. Sections~\ref{sec:hopf}--\ref{sec:nilpotent} recover group operations and show that a nilpotent component group forces a single successful generator whenever comparison is geometrically possible. Sections~\ref{sec:pencils} and~\ref{sec:towers} treat explicit two-slice families and extension towers. Sections~\ref{sec:effective} and~\ref{sec:support} give effective bounds, a description of the linear systems and a reduction to small contraction rank.

\section{Why geometric components suffice}\label{sec:descent}

We work with reduced groups over $\kk$. All groups below arise by extension of scalars from a finite field followed by reduction, so the action of $F$ is defined throughout. Over a perfect field reduced algebraic groups are smooth. The identity component is irreducible and all other connected components are its translates. These facts and the homomorphism theorem may be found in \cite{Milne}. We detail how they enter, since the projection used here need not be separable.

\begin{lem}\label{lem:torsor}
Let a nonempty variety $Y$ over $\kk$ be a translate $xH$ of a reduced algebraic subgroup $H$ in a linear algebraic group over $k$. Suppose $Y$ and $H$ are $F$-stable. A component of $Y$ contains an $F^j$-fixed point exactly when it is $F^j$-stable.
\end{lem}
\begin{proof}
A fixed point belongs to a unique component. In the other direction choose $y$ on the stable component, so $F^j(y)=yh$ for $h\in H^\circ$. The group $H^\circ$ descends to $k_j$. Lang's theorem \cite{Lang}, applied also with inversion of the variable, gives $a\in H^\circ$ with $a F^j(a)^{-1}=h$. Then $F^j(ya)=ya$.
\end{proof}

For the action $(A,B,P)S=(A(PS)_i B^{-1})_i$, a nonempty $\cT$ is a right torsor under the stabilizer $H$ of $S$. Projection to the last factor restricts to a homomorphism $\pi$ on $H$. Its geometric image $J$ is closed in $\G_m$. Indeed a constructible subgroup contains a relatively open dense subset of its closure, so it is open there by translation, and its complement is open by the coset decomposition. In particular $\cP$ is a translate of $J$.

\begin{lem}\label{lem:projection}
Projection induces an $F$-equivariant bijection on components of $\cT$ and $\cP$.
\end{lem}
\begin{proof}
The empty case is immediate. The kernel of $\pi$ consists of invertible endomorphisms of the two spaces commuting with every labeled arrow of $S$. It is the open set in a vector space where the product of the two determinants is nonzero. This set contains the identity and is irreducible. Now $\pi(H^\circ)$ is closed, connected and of finite index in $J$, so it equals $J^\circ$. If $\pi(h)\in J^\circ$ then $h$ differs from an element of $H^\circ$ by an element of the connected kernel. Hence $h\in H^\circ$. This gives the bijection for the groups, and translation gives the bijection for the two transporters. Projection commutes with $F$ even when the translating point was chosen only over $\kk$.
\end{proof}

Together these lemmas prove \eqref{eq:profile}, without any algorithmic input. In particular the smallest successful degree is at most the number of components if $\cT$ is nonempty. Given the cycle list we can discard all lengths that are proper multiples of another length on the list. What remains is the unique set of divisibility-minimal elements of $\cD(S,T)$. Membership for a binary input $j$ then takes only integer remainder tests.

\begin{ex}[A warning about auxiliary choices]\label{ex:aux}
Over $\F_2$ the two open conditions $z\ne 0$ and $1+z\ne 0$ hold simultaneously on a nonempty irreducible open subset of the affine line, yet never at a ground-field point. A fixed component of this open set need not have a rational point. We will transfer its component data back to a coset before applying Lemma~\ref{lem:torsor}.
\end{ex}

\section{A numerical test for strict isomorphism}\label{sec:hom}

\subsection{The two constant algebras}
A list $M$ is a representation of the quiver with two vertices and $m$ parallel arrows between them. We call it a labeled list when changes of arrows are disallowed. In that category
\[
 \Hom(M,N)=\{(X,Y):XM_i=N_iY\text{ for all }i\}.
\]
Composition is componentwise multiplication in the order of application from right to left. The Hom equations and multiplication on endomorphisms commute with every field extension. Put
\[
 \begin{aligned}
 E_S&=\End(S),& R_S&=\dim(E_S/\rad E_S),\\
 E_T&=\End(T),& R_T&=\dim(E_T/\rad E_T).
 \end{aligned}
\]
Here $\rad$ denotes the Jacobson radical. The first saving is that
\begin{equation}\label{eq:fixed}
                 \End(PS)=E_S
\end{equation}
inside the same space of matrix pairs for \emph{every} invertible $P$, after the appropriate scalar extension. Take invertible linear combinations of the arrow equations and reverse the combinations.

If $a=0$ or $b=0$, every list is zero, $\cT$ is the entire product group and there is exactly one component. Henceforth $a,b>0$. Compute $E_S,E_T$ by linear equations. Equip each with its multiplication table by multiplying pairs and solving for coordinates. A geometric solution of \eqref{eq:action} induces an algebra isomorphism, so reject if the two dimensions differ. Write $d_0$ for the common dimension.

\subsection{Radicals in small characteristic}
The polynomial-time computation of radicals over finite fields has a substantial history, including Friedl and R\'onyai \cite{FR}. We give a direct construction for the scalar extensions needed in \eqref{eq:fixed}. The ordinary trace pairing on the regular module can be zero even on a simple algebra, as happens for $\Mat_p(k)$ in characteristic $p$.

\begin{lem}\label{lem:rad}
Given a unital associative algebra $E$ of dimension $h$ over $k$ by structure constants, one can find by deterministic polynomial-time linear algebra and characteristic polynomials the subspace whose extension to $\kk$ is $\rad(E\otimes_k\kk)$. This subspace is $\rad E$.
\end{lem}
\begin{proof}
Write $L_x$ for left multiplication. Over $\kk$ use the Wedderburn--Artin theorem and write the quotient by the geometric radical as $\prod_i\Mat_{n_i}(\kk)$. Denote the image of $x$ in factor $i$ by $x_i$. If $a_i$ is the multiplicity of the simple module of type $i$ in a composition series of the left regular module, then $1\le a_i\le h$. Positivity holds because the regular module surjects onto every simple module. In a basis respecting the series, block triangularity gives
\begin{equation}\label{eq:detreg}
     \det(I+t L_{xy})=\prod_i \det(I+t x_i y_i)^{a_i}.
\end{equation}
The decompositions and $a_i$ are used only to prove correctness.

Start at $U_0=E$. At step $j$ with $p^j\le h$ the invariant is
\[
 U_j\otimes_k\kk=\{x:x_i=0\ \text{for }p^j\nmid a_i\}.
\]
For $x$ in this space and arbitrary $y$, the coefficient of $t^{p^j}$ in \eqref{eq:detreg} is
\begin{equation}\label{eq:trace}
 \left(\sum_{p^j\mid a_i}(a_i/p^j)\Tr(x_i y_i)\right)^{p^j}.
\end{equation}
Indeed each nontrivial factor is a $p^j$th power, and the coefficient of $t$ in their product before raising to that power is the indicated sum. The multiplicities are divided in the integers before reduction modulo $p$.

Compute this coefficient for every pair from a basis of $U_j$ and a basis of $E$, and apply the inverse $p^j$-power automorphism of $k$ entrywise. Over $\kk$ the result is the matrix of the bilinear pairing inside the parentheses, since $p^j$th roots are unique. Form its left kernel $U_{j+1}$ in $U_j$. The matrix trace pairing is nondegenerate in all characteristics by testing matrix units. The tuple $(y_i)_i$ is arbitrary by surjectivity onto the quotient. This proves the invariant at the next step.

When $p^j>h$ all factors must vanish. The subspace obtained is a nilpotent ideal, and every nilpotent ideal maps to zero in the geometric semisimple quotient. This proves both radical assertions. Inverse Frobenius on $k$ uses exponentiation with the Frobenius index reduced modulo $[k : \F_p]$. There are at most $1+\lfloor\log_2 h\rfloor$ rounds, each on at most $h^2$ basis pairs. All matrices and polynomial degrees here have size polynomial in $h$.
\end{proof}

\subsection{Replacing an invertible element by a rank}
After rejecting $R_S\ne R_T$, put $R=R_S=R_T$. For a geometric $P\in\G_m$ let $M=PS$, $N=T$ and
\[
       W=\Hom(M,N),\qquad W'=\Hom(N,M).
\]
Suppress extension of scalars in notation. Let $\rho$ be the rank of the linear map
\begin{equation}\label{eq:pair}
 W\longrightarrow\Hom_{\kk}\bigl(W',E_S/\rad E_S\bigr),
              \quad x\longmapsto(y\longmapsto yx+\rad E_S).
\end{equation}
\begin{prop}\label{prop:pair}
Let $s_i,t_i$ be the multiplicities of each indecomposable type occurring in $M\oplus N$ in the two respective summands. Over $\kk$,
\begin{equation}\label{eq:sums}
 R_S=\sum_i s_i^2,\qquad R_T=\sum_i t_i^2,\qquad
                         \rho=\sum_i s_i t_i .
\end{equation}
Consequently $M\simeq N$ as labeled lists if and only if $\rho\ge R$ after the preceding rejections.
\end{prop}
\begin{proof}
Finite-dimensional quiver representations admit Krull--Schmidt decompositions. For completeness, a decomposition into indecomposables exists by induction on total dimension. Fitting's kernel-image decomposition for a sufficiently high power of an endomorphism of an indecomposable shows that every endomorphism is invertible or nilpotent. This gives a local endomorphism algebra, since for every nonunit $u$, $1-u$ is a unit. Its residue division algebra over $\kk$ is just $\kk$ by finite dimensionality and algebraic closedness. Uniqueness of the multiplicities follows by Krull--Schmidt \cite{Krause}.

Let $D=\End(M\oplus N)$ and let $e,f$ project onto the two summands. Modulo $\rad D$, the projections onto individual indecomposable summands give primitive idempotents. Indeed each corner is local and its semisimple image is a division algebra. Here for any idempotent $u$ one has
\[
            \rad(uDu)=u(\rad D)u .
\]
The right hand side is nilpotent and the quotient is a corner of a semisimple algebra, hence semisimple. Two such primitive idempotents belong to the same simple block precisely when the corresponding summands are isomorphic. To see the nontrivial direction, lift mutual inverse matrix units from the quotient. Their composites are congruent to the two identity maps modulo the radicals of the corners, so both composites are invertible and the original summands are isomorphic.

It follows that the quotient of $D$ is the product of the matrix algebras of sizes $s_i+t_i$, with $e,f$ giving complementary blocks of ranks $s_i,t_i$. The two diagonal corners give the first two formulas in \eqref{eq:sums}. The off-diagonal corners $fDe$ and $eDf$ map onto the two products of rectangular blocks, and composition in \eqref{eq:pair} is their ordinary block product in the quotient. Every nonzero rectangular matrix is detected by left multiplication by some reverse matrix unit. Thus the rank is the sum of the dimensions of the forward rectangular blocks, as claimed.

Finally $R_S+R_T-2\rho=\sum_i(s_i-t_i)^2$ in the integers. When $R_S=R_T=R$, the test $\rho\ge R$ is equivalent to equality of every multiplicity. No test of equality in the prime field would justify this inference.
\end{proof}

\begin{ex}
For a single zero arrow between two one-dimensional spaces, the endomorphism algebra is $k\times k$. On the two copies of this representation, \eqref{eq:pair} has rank two. Taking a trace of the identity instead would give zero in characteristic two. The rank formula treats the two simple factors separately even though the algorithm never splits the algebra.
\end{ex}

\section{Eliminating the large basis changes}\label{sec:compress}

The rank test in Proposition~\ref{prop:pair} involves spaces whose bases change with $P$. To encode it we construct a redundant spanning family over a whole rank stratum. A family is allowed to have zero or repeated members. This freedom makes it possible to use one polynomial matrix in place of a collection of charts indexed by minors.

\subsection{A uniform rank polynomial}

Let $H$ be a $u\times v$ matrix over any field $K$. For $1\le l\le\min(u,v)$ define
\[
 U_l(t)=(t^{ij})_{\substack{1\le i\le l\\ 1\le j\le u}},
 \qquad
 V_l(s)=(s^{ij})_{\substack{1\le i\le v\\ 1\le j\le l}},
 \qquad
 \delta_l(t,s)=\det(U_l(t) H V_l(s)).
\]
Set $\delta_0(t,s)=1$, and take the zero polynomial for $l>\min(u,v)$. Denote by $\mathcal L_l(H)$ the coefficient list of $\delta_l$ in the two formal variables. A nonzero list has at least one nonzero entry.

\begin{lem}\label{lem:rank}
The list $\mathcal L_l(H)$ is nonzero if and only if $\rk H\ge l$.
\end{lem}
\begin{proof}
The forward implication follows by taking ranks over $K(t,s)$. For the converse with $l>0$ take $l$ independent columns $H_0$ of $H$. Scan the rows of $H_0$ in decreasing order of the row number and keep a row when it increases the rank of those kept. Let $J=\{j_1<\cdots<j_l\}$ be the result. The number of selected rows in a suffix is the rank of that suffix. Consequently for any row basis $J'=\{j'_1<\cdots<j'_l\}$ we have $j_i\ge j'_i$ for every $i$. In the determinant of the $J$-columns of $U_l$ the term of highest degree is unique, of degree $\sum_i i j_i$. Swapping any inversion in the pairing of the two increasing index lists strictly increases that degree. It follows that among nonzero terms of the Cauchy--Binet expansion of $\det(U_l H_0)$, the leading term of the $J$ summand cannot cancel. Thus $U_l H$ has row rank $l$ over $K(t)$. Apply the same argument to its transpose with the new variable $s$ to conclude.
\end{proof}

This proof applies over every extension field and after any specialization of any further parameters of $H$. It uses no evaluation of $t,s$. In particular the argument works when every specialization in $K$ of a nonzero rank polynomial happens to vanish.

\subsection{An adjugate identity on the rank stratum}

\begin{lem}\label{lem:kernel}
Suppose $\rk H=r>0$. Write $U=U_r(t)$, $V=V_r(s)$, $D=UHV$ and
\begin{equation}\label{eq:kernel}
                 K_H(t,s)=\det(D) I_v-V\adj(D)UH.
\end{equation}
The union of the columns of the coefficient matrices of $K_H$ spans $\ker H$ over the original field. For $r=0$ the identity matrix suffices.
\end{lem}
\begin{proof}
Over $K(t,s)$ the matrix $D$ is invertible. Since $HV$ has $r$ independent columns, its image is exactly the image of $H$. Thus $H=HV D^{-1}UH$. Multiplication by $\det(D)$ gives $H K_H=0$ as a polynomial identity, placing every coefficient column in the kernel. Conversely, for $w\in\ker H$ we have $K_H w=\det(D)w$. Take any nonzero coefficient of $\det(D)$ in this equality. The resulting coefficient matrix has $w$ in its image. This proves the assertion.
\end{proof}

\begin{ex}[Moving pivots]
For $H=(x\ \ y)$ and $r=1$ one obtains
\[
 K_H=t\begin{pmatrix} s^2 y&-s y\\ -s^2 x&s x\end{pmatrix}.
\]
On the punctured plane its coefficient columns span the moving line. At the origin the formula vanishes and the rank-zero prescription is necessary. The next step fixes the ranks in advance precisely to avoid such an exceptional fiber.
\end{ex}

\subsection{The slice equations}

Let $H_+(P),H_-(P)$ be the two homogeneous linear systems for $W,W'$, with $v=a^2+b^2$ columns each. Their entries have degree at most one in the $m^2$ slice parameters. Isomorphism forces $\dim W=\dim W'=d_0$. Thus set $r=v-d_0$. If $r$ exceeds either number of rows we can reject. Impose
\begin{equation}\label{eq:stratum}
    \mathcal L_{r+1}(H_\pm)=0,\qquad
    \mathcal L_r(H_\pm)\ne 0,\qquad
    \det P\ne0 .
\end{equation}
Here list equality to zero means that every entry vanishes. Produce polynomial pairs $x_i(P),y_j(P)$ by Lemma~\ref{lem:kernel} for $H_+,H_-$, respectively. They span the two Hom spaces at every geometric point satisfying \eqref{eq:stratum}.

Choose coordinates on $E_S/\rad E_S$ and extend the linear quotient map arbitrarily from $E_S$ to $\Mat_a(k)\oplus\Mat_b(k)$ by basis completion. Call the extension $\lambda$. Form
\begin{equation}\label{eq:large}
     C(P)_{(j,\alpha),i}=\lambda_\alpha(y_j(P)x_i(P)),
                  \qquad 1\le\alpha\le R .
\end{equation}
On the stratum each product lies in $E_S$ by \eqref{eq:fixed}. The map from a coordinate space to $W$ determined by the $x_i$ is onto. Evaluation at the $y_j$ is injective on the space of maps from $W'$ to the quotient. Hence the rank of $C(P)$ is exactly $\rho$. We require $\mathcal L_R(C(P))\ne0$. By Proposition~\ref{prop:pair} these conditions describe the geometric points of $\cP$ exactly.

\subsection{Open tests without enumerating charts}

For each required nonzero list $L=(f_0,\ldots,f_w)$, including $(\det P)$, use the polynomial $g_L(P,z)=\sum_{i=0}^w f_i(P)z^i$. Let $G=\prod_L g_L$, with the same variable $z$ in each factor. Define an affine scheme $X$ by all coefficient equalities in \eqref{eq:stratum} and the additional equation
\begin{equation}\label{eq:aux}
                        uG(P,z)=1.
\end{equation}
Only the $m^2$ entries of $P$ and $z,u$ are coordinates. The earlier compression variables disappear on taking coefficients.

\begin{prop}\label{prop:reduction}
The projection $X\to\cP$ on reduced geometric varieties induces an $F$-equivariant bijection of components. The dense equations of $X$ are computable in deterministic polynomial bit time for fixed $m$.
\end{prop}
\begin{proof}
At each geometric $P$, the polynomial $G(P,z)$ is nonzero precisely when all the open conditions hold, because $\kk[z]$ is a domain. Then some $z\in\kk$ avoids its roots and $u$ is forced. The reduced geometric locus over any component $Y$ of $\cP$ is isomorphic to the open $G\ne0$ in $Y\times\A^1$. Indeed \eqref{eq:aux} is localization at $G$, and the two reduced locally closed descriptions agree on geometric points. The variety $Y$ is irreducible by Section~\ref{sec:descent}, so that open is irreducible. These preimages are nonempty, disjoint and open and closed in the reduced geometric locus. Projection commutes with $F$.

For the size bound consider a matrix with at most $M$ rows and columns, with entries of parameter degree at most $D_0$. Each formal exponent $ij$ is at most $M^2$. A compressed determinant has degree at most $M^3$ in each auxiliary variable and at most $M D_0$ in the parameters. The same bounds, enlarged by a factor of two, suffice in \eqref{eq:kernel} by expanding the adjugate into minors. There are polynomially many coefficients and columns, so the dimensions and degrees in \eqref{eq:large} are again polynomial. One further compression suffices. Polynomial operations are in a bounded number of variables, and coefficient extraction and \eqref{eq:aux} preserve polynomial size.

For clarity, determinants can be computed division-free over the polynomial ring, as in Berkowitz's method \cite{Berkowitz,Soltys}. A direct degree check comes from bordering a matrix $D$ by one row and column. For a scalar $c$, row $v$ and column $w$ the characteristic polynomial of the bordered matrix is
\[
 \det(xI-D)\bigl(x-c-v(xI-D)^{-1}w\bigr).
\]
Compute its polynomial part by replacing the inverse with the series $\sum_{\nu\ge0}D^\nu x^{-1-\nu}$ through $\nu=\dim D-1$. The identity follows by the Schur complement over Laurent series. If $D$ is empty the output is $x-c$. Recursion on trailing submatrices uses polynomially many operations, and each coefficient or power uses products of at most the matrix size in original entries. The same computation on each deleted row and column gives the adjugate. This accounts for intermediate degrees as well as output degrees.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}, assuming Theorem~\ref{th:algebra}]
Use the preliminary tests, then construct $X$ and apply Theorem~\ref{th:algebra} with $h=m^2+2$. Proposition~\ref{prop:reduction} and Lemma~\ref{lem:projection} transfer the computed cycles to $\cT$. Lemma~\ref{lem:torsor} gives \eqref{eq:profile}. None of these steps asks whether \eqref{eq:aux} has a solution over $k_j$.
\end{proof}

\section{Bounded representatives for the component algebra}\label{sec:algebra}

Let $R=k[x_1,\ldots,x_h]/I$, $X=\Spec R$, and write $\bar R=R\otimes_k\kk$. Polynomial degrees will always refer to ambient representatives, not to intrinsic degrees of functions on $X$. We first establish existence of sufficiently short representatives over $\kk$. The algorithm works over $k$ throughout.

\subsection{Linear relations and nilpotence}

Increase $d$ to at least one. For fixed $j\ge1$ put
\[
             H_j(D)=2D+2(D^2+D)^{2^j}\qquad(D\ge1).
\]
If generators $f_i$ and a target $g$ in $j$ variables have degrees at most $D$ and $g$ belongs to the ideal they generate, there is a certificate $g=\sum_i v_i f_i$ with $\deg(v_i f_i)\le H_j(D)$ for all nonzero terms. This loose bound follows from the commutative case of Aschenbrenner and Leykin \cite[Corollary 0.3]{AL}, in the tradition of Hermann \cite{Hermann}. Zero generators may be removed. In particular, for a list of polynomials $w_i$ of degrees at most $D$, one can find all relations
\[
            \sum_i a_i w_i\in I,\qquad a_i\in k,
\]
by increasing $D$ to cover the generators, comparing coefficients with bounded unknown multipliers of those generators, and projecting the linear solution space onto the $a_i$ coordinates. This works after any field extension. The number of monomials through degree $L$ is $\binom{L+h}{h}$. At fixed $h$ the resulting linear systems have polynomial size in the degree and list lengths.

A related elementary consequence will also be useful. If $w$ of degree at most $D$ vanishes on every geometric point of $X$, then
\begin{equation}\label{eq:nil}
            w^{\,1+H_{h+1}(d+D+1)}\in I
\end{equation}
over the field of its coefficients, with the ideal extended if needed. If $w=0$ there is nothing to prove. Otherwise $I$ and $1-yw$ generate the unit ideal by the Nullstellensatz. In a bounded certificate substitute $y=1/w$ and clear denominators. The bound on the $y$-degrees of the multipliers of the original generators gives \eqref{eq:nil}. The same method with target one detects the empty scheme, for which we return the zero algebra.

\subsection{A degree budget for separating components}

We recall the degree estimates used below. For an irreducible affine variety $Z$ of dimension $r$, $\deg Z$ is the degree of its projective closure. The dimension of functions on $Z$ represented in degree at most $s$ has leading term $\deg(Z)s^r/r!$ by homogenization and the Hilbert polynomial. For a nonzero function of degree $D\ge1$ on an irreducible variety, the sum of the degrees of the components of its zero set is at most $D\deg Z$. Indeed multiplication by the homogenized function on the homogeneous domain is injective in every degree. Taking the difference of the Hilbert polynomials at $s$ and $s-D$ gives the hypersurface section degree. The minimal primes of the nonempty section have codimension one, and each contributes its degree with positive multiplicity. Discarding components at infinity only decreases the sum. In dimension zero a nonzero restriction has empty zero set. This is the hypersurface case of the degree inequalities used in elimination theory \cite{Heintz}.

For a scheme defined by any number of equations of degree at most $d$, it follows that
\begin{equation}\label{eq:delta}
                   \sum_{Z}\deg Z\le \Delta=(1+d)^h,
\end{equation}
summing over the geometric irreducible components without multiplicity, of all dimensions. One way to keep the bound independent of the number of equations is to assign each current irreducible piece $Z$ the budget $(1+d)^{\dim Z}\deg Z$. Start from affine space. Intersect each piece with the next equation, retaining pieces on which the equation vanishes identically. The budget cannot increase by the hypersurface estimate. Deleting repetitions and pieces contained in others cannot increase it either.

\begin{lem}\label{lem:sep}
Any union of geometric irreducible components of $X$ is set-theoretically defined by polynomials of degrees at most $\Delta$.
\end{lem}
\begin{proof}
First consider the projective closure $Y\subset\PP^h$ of a single component of dimension $r<h$. For every point $x\notin Y$ we construct an equation vanishing on $Y$ but not at $x$. In codimension one use the hypersurface equation. Otherwise, choose $r+1$ successive hyperplanes through $x$, each avoiding containment of every remaining irreducible piece of $Y$ and independent of those already chosen. Such choices exist over the infinite algebraically closed field. Their intersection is a codimension-$(r+1)$ linear space $L$ disjoint from $Y$. Project to $\PP^{r+1}$ from a hyperplane of $L$ avoiding $x$. The fiber through $x$ misses $Y$. Every fiber on $Y$ is finite, since a positive-dimensional projective subvariety of a fiber closure would meet the center. The image of $Y$ is closed of dimension $r$ and thus a hypersurface. Its homogeneous coordinate ring injects by linear substitution into that of $Y$, so comparison of the leading Hilbert terms bounds the image degree by $\deg Y$. Pull back its equation.

Restricting to the affine chart and taking a linear basis suffices for one component. For a union take all products of one equation per constituent. This separates each exterior point, and the degree bound follows from \eqref{eq:delta}. Affine space requires no equations, and the empty set is cut out by one.
\end{proof}

\subsection{Lifting through the given ideal}

The clopen subsets of a spectrum correspond to idempotents \cite[Tag 00EE]{Stacks}. The finitely many components of $\Spec\bar R$ are clopen. Their indicator idempotents $e_Y$ span an algebra isomorphic to a product of copies of $\kk$, permuted under scalar Galois action. The following bounds make this observation effective even when $I$ has embedded primes. Put
\begin{equation}\label{eq:bounds}
 E=1+H_h(\Delta),\quad
 N=1+H_{h+1}(d+2E+1),\quad B=(2N+2)E.
\end{equation}

\begin{lem}\label{lem:lifts}
For each component $Y$, the element $e_Y$ has a polynomial representative of degree at most $B$ whose ambient first partial derivatives all belong to $I_{\kk}$.
\end{lem}
\begin{proof}
The sets $Y$ and its complement in the geometric locus are disjoint unions of irreducible components. By Lemma~\ref{lem:sep} and a certificate for one for the combined equations, there is a polynomial $v$ of degree at most $E$ equal to one on $Y$ and zero on its complement. Take the part of the certificate multiplying equations of the complement. When $Y$ is the only component take $v=1$. By \eqref{eq:nil}, $(v(v-1))^N\in I_{\kk}$.

Use the Chinese remainder theorem in $\kk[t]$ to choose $Q$ of degree below $2N+2$ satisfying
\[
             Q\equiv0\bmod t^{N+1},\qquad
             Q\equiv1\bmod(t-1)^{N+1}.
\]
Then $Q(v)^2-Q(v)$ belongs to $I_{\kk}$. The derivative $Q'$ is divisible by $t^N(t-1)^N$ in every characteristic, so all first partial derivatives of $Q(v)$ belong to $I_{\kk}$. Its idempotent class has the desired geometric values and therefore equals $e_Y$. Indeed idempotents with the same values agree, since both products of one with the complement of the other are nilpotent idempotents.
\end{proof}

The bounded classes of degree at most $B$ form a finite-dimensional $k$-space $W\subset R$, computable by the relation procedure. The span of the $e_Y$ in $W\otimes_k\kk$ is defined over $k$. For example, in coordinates of a $k$-basis, its unique reduced echelon matrix is fixed by coefficient Frobenius. Its descended space is $\cC(X)$, closed under multiplication by scalar extension. This also proves the existence assertion in the introduction. No decomposition of the geometric locus enters the algorithm.

\section{Finding functions constant on the components}\label{sec:find}

We will compute a subspace $V$ with
\begin{equation}\label{eq:between}
       \cC(X)\subseteq V\subseteq\cC(X)+\sqrt{(0)}\subseteq R.
\end{equation}
Here $\sqrt{(0)}$ denotes the nilradical of $R$. A class over $k$ whose values on each geometric component are constant is in the right hand space. Indeed the sum of those constants times the corresponding idempotents is invariant under coefficient Frobenius and therefore belongs to $\cC(X)$. Subtracting gives a class vanishing on the entire geometric locus. This explains why we will only need assertions about values when proving the upper inclusion.

\subsection{Small characteristic}

For $p\le B\Delta$ start with $W_0=W$ and iterate
\[
          W_{i+1}=\{a\in W_i:a^p\in W_i\}.
\]
If $u_1,\ldots,u_s$ is a basis of $W_i$, the condition on $\sum c_\nu u_\nu$ is that $\sum c_\nu^p u_\nu^p$ belong to $W_i$. It is a linear system in the $c_\nu^p$. Its solution space gives a basis for $W_{i+1}$ by inverse Frobenius on each coordinate. All representatives of the $u_\nu$ are maintained in degree at most $B$, so the test involves degree at most $pB\le B^2\Delta$. The algorithm stops at equality after at most $\dim W+1$ tests.

Take $V$ equal to the stable space. The component algebra survives every step since it is closed under powers. For $a\in V$, all the classes $a,a^p,a^{p^2},\ldots$ lie in the same finite-dimensional $k$-space, so $a$ satisfies a nonzero polynomial over $k$. Its geometric values lie in a finite discrete set and hence are constant on each connected component. This proves \eqref{eq:between} without ever computing the high powers in this argument.

\subsection{Large characteristic}

For $p>B\Delta$ use the image in $W$ of all polynomials $v$ of degree at most $B$ satisfying
\begin{equation}\label{eq:partials}
                 \partial v/\partial x_i\in I\qquad(1\le i\le h).
\end{equation}
These are linear conditions on representatives. They must be imposed before passing to classes, since an ambient partial derivative does not generally descend through $I$. After base change the image contains every component idempotent by Lemma~\ref{lem:lifts}. The formation of the kernel of a linear system followed by a linear image commutes with base change, proving the lower inclusion in \eqref{eq:between}.

For the reverse inclusion we give a degree argument that counts inseparable field degree without any generic smoothness assumption on a projection.

\begin{lem}\label{lem:growth}
Let $Z$ be an integral affine variety of dimension $r\ge1$ over an algebraically closed field $K$. Suppose $v$ is an ambient polynomial of degree at most $B\ge1$ that is nonconstant on $Z$. Choose $r-1$ coordinate functions $t_1,\ldots,t_{r-1}$ completing $v$ to a transcendence basis of $K(Z)$. Then
\[
           [K(Z):K(v,t_1,\ldots,t_{r-1})]\le B\deg Z.
\]
\end{lem}
\begin{proof}
The basis can be completed as stated because the coordinate functions generate $K(Z)$ and $v$ is transcendental over $K$. The extension is algebraic and finitely generated, hence finite. Choose a field basis $u_1,\ldots,u_D$, multiplying all elements by a common nonzero denominator so that they are polynomial functions of degrees at most some $C$. The products
\[
        u_i v^\ell t_1^{\alpha_1}\cdots t_{r-1}^{\alpha_{r-1}},
          \qquad B\ell+|\alpha|\le s
\]
are $K$-linearly independent by the two independence statements. Each has degree at most $s+C$. For a fixed $i$ their number has leading term $s^r/(Br!)$. In detail it equals
\[
       \sum_{\ell=0}^{\lfloor s/B\rfloor}
                       \binom{s-B\ell+r-1}{r-1}
            =\frac{s^r}{B r!}+O_{B,r}(s^{r-1}),
\]
by summing the polynomial in $s-B\ell$, including the case $r=1$. Compare with the leading Hilbert term $\deg(Z)s^r/r!$ for degree $s+C$ to obtain the bound.
\end{proof}

Now suppose a representative satisfying \eqref{eq:partials} is nonconstant on some irreducible component $Z$ over $\kk$. Its differential in the function field is zero. Over the perfect ground field $\kk$ the space of differentials of $\kk(Z)$ has dimension $r=\dim Z$. If the finite extension in Lemma~\ref{lem:growth} were separable, the differentials of $v,t_1,\ldots,t_{r-1}$ would span this space, by the exact sequence of differentials and vanishing of relative differentials \cite[Section 10.158]{Stacks}. This is impossible with $dv=0$. An inseparable finite extension in characteristic $p$ has degree at least $p$, contradicting $B\deg Z\le B\Delta<p$. Thus the restriction is constant on every irreducible component. The constants agree on intersecting components, giving \eqref{eq:between}.

\begin{ex}[Why the degree of the variety matters]
Over a field of characteristic $p$, on the curve $y=x^p$ the linear function $y$ has zero differential in the function field but is nonconstant. For $v=y$ the bound in Lemma~\ref{lem:growth} is attained, with $B=1$ and $\deg Z=p$. This example concerns the function-field differential used in the proof. Its ambient derivative with respect to $y$ is one.
\end{ex}

\section{Removing nilpotents and reading the cycles}\label{sec:count}

\subsection{A polynomial bound for the generated algebra}

Let $D$ be the unital algebra generated inside $R$ by $V$, with basis $v_1,\ldots,v_s$ of the latter space represented in degrees at most $B$. The inclusions \eqref{eq:between} remain true for $D$ because $\sqrt{(0)}$ is an ideal. Each $v_i$ has at most $\Delta$ distinct geometric values, and the monic polynomial $h_i$ with exactly those roots, each included once, belongs to $k[t]$ by Frobenius stability. By \eqref{eq:nil},
\[
         h_i(v_i)^L=0,\qquad L=1+H_{h+1}(d+B\Delta+1).
\]
The polynomial equations are monic of degree at most $\Delta L$. Their existence shows that $D$ is spanned by monomials in the $v_i$ with individual exponents less than $\Delta L$. We need neither the equations themselves nor a list of those monomials. The number of formal monomials in $s$ symbols can be very large. Their images, however, all have representatives in the original $h$ variables of degrees at most $Bs\Delta L$, giving
\begin{equation}\label{eq:dim}
                     \dim D\le M=\binom{Bs\Delta L+h}{h}.
\end{equation}

Start with the span of one and at each round adjoin the products of current basis elements by each $v_i$. Use the linear relation procedure to retain a basis of independent products. Upon equality the span is stable under multiplication by the generators and equals $D$. There are at most $M+1$ rounds and the tested representatives have degree at most $B(M+1)$. The products of the resulting basis elements have degree at most $2B(M+1)$. The same relation procedure therefore computes the multiplication table in polynomial time for fixed $h$.

\subsection{Stable image and quotient dimensions}

The map $\Phi\colon D\to D$, $a\mapsto a^q$, is $k$-linear. Compute it on basis elements by binary powering in the table, in polynomial time in $\dim D$ and $\log q$. Compute its stable image by iterating on subspaces. This image is exactly $\cC(X)$. Indeed $\Phi$ acts bijectively on $\cC(X)$, a product of finite separable fields, while sufficiently high powers kill the nilpotent parts of every member of a fixed finite basis of $D$. This proves the equality by \eqref{eq:between}. Linear combinations of our representatives and restriction of multiplication give the desired basis and table.

Write $L_0=\cC(X)$, $n=\dim L_0$. For $1\le j\le n$ compute the integer
\begin{equation}\label{eq:ideal}
      f_j=\dim_k L_0/\bigl(\Phi^j(a)-a:a\text{ in a basis of }L_0\bigr),
\end{equation}
where the parentheses mean the \emph{ideal} generated by the displayed differences. Its vector space is obtained by multiplying the generators by all basis elements and taking their span. Over $\kk$, the algebra is a product with one slot for each geometric component. The $\kk$-linear extension of $\Phi$ permutes the slots. In fact for a $k$-defined $a$ and a geometric point $x$ we have $a(x)^q=a(Fx)$, so the extension is pullback by the permutation $F$. The differences all vanish in a given slot if and only if that slot is fixed by $F^j$. Otherwise at least one difference is nonzero there, so the ideal contains the corresponding primitive idempotent. Extension of scalars preserves dimension, proving that $f_j$ is exactly the number of fixed components.

It follows in ordinary integers that
\[
           f_j=\sum_{e\mid j} e c_e,\qquad
           c_j=\frac{f_j-\sum_{e\mid j,\ e<j}e c_e}{j}.
\]
These formulas work even when $p$ divides $j$. The dimension of $\ker(\Phi^j-1)$ counts orbits of $F^j$ and generally differs from $f_j$. The calculation stops at $n$ since no cycle can be longer. Together with \eqref{eq:bounds} and \eqref{eq:dim}, this completes the proof of Theorem~\ref{th:algebra}.

\begin{ex}[An intersection, a thickening and a quadratic orbit]
Over $\F_2$ take $X$ in the plane with ideal
\[
                   (xy)\cap\big((x^2+x+1)^2,y-1\big).
\]
The ideals are comaximal since $y=1$ on the second locus and $x$ is a unit there. The two axes meet and hence give a single connected component. The other factor contributes two conjugate geometric components, both nonreduced. The component algebra is $\F_2\times\F_4$. The Frobenius fixed space has dimension two, but \eqref{eq:ideal} gives $f_1=1$, $f_2=3$, $f_3=1$. Thus the cycle counts are $c_1=c_2=1$ and $c_3=0$. This distinguishes the component calculation both from counting irreducible pieces and from taking only a linear fixed space.
\end{ex}

\section{Variants and a separate decision argument}\label{sec:variants}

\subsection{Simultaneously mixed arrows}
The restriction to two large spaces is unnecessary. Consider a finite directed multigraph with a vector space at every vertex. Divide the arrows into ordered bundles of $m$ parallel arrows, with the endpoints allowed to vary between bundles. The same $P$ mixes the arrows in every bundle. We permit loops, an unbounded number of vertices and bundles, and arbitrary additional labeled arrows unaffected by $P$.

\begin{cor}\label{cor:quiver}
The conclusions of Theorem~\ref{th:main} hold for such diagrams with independent invertible changes at the vertices. The cost is polynomial in the explicit diagram size, the sum of the vertex dimensions and $\log q$ at fixed $m$. One can also restrict $P$ to a closed algebraic subgroup of $\G_m$ defined over $k$ by supplied equations in the entries of $P$, with polynomial dependence on their number and degrees.
\end{cor}
\begin{proof}
Use vertex endomorphisms and the arrow equations for all bundles simultaneously. An invertible mixing recovers the original arrows in each bundle, so \eqref{eq:fixed} is unchanged. The endomorphism space lies in the product of the vertex matrix spaces with dimension sum $\sum_v n_v^2$, where $n_v$ are the vertex dimensions. Zero total dimension can be treated directly by taking the full allowed mixing group. In all other cases the radical and Krull--Schmidt arguments apply verbatim to finite-dimensional representations of this quiver. In particular the path algebra need not be finite dimensional, since the endomorphism algebra of a given representation is. There are $\sum_v n_v^2$ unknown coordinates in each Hom system and a polynomial number of arrow equations. The geometric kernel of the projection is still a nonempty determinant open in the endomorphism space. Adding the subgroup equations to \eqref{eq:stratum} leaves the projected locus a coset whenever nonempty. The rest of the proof uses only these properties.
\end{proof}

For example one may impose $\det P=1$, or require $P$ to preserve a specified flag of slice coordinates. These restrictions affect the small group. Imposing a determinant condition on a large space instead can disconnect the geometric kernel. For a representation with only scalar endomorphisms a determinant condition on an $a$-dimensional vertex cuts the scalar group down to the $a$th roots of unity. Such a representation exists, for example, with a single vertex carrying as labeled loops all the matrix units. When $a>1$ is prime to the characteristic the new kernel has $a$ components. Thus the component bijection in Lemma~\ref{lem:projection} cannot be used in that generality.

\subsection{How to recover a decision-only proof}

There is a second way to use the polynomial lists. For each nonzero list individually choose one of its entries and require that entry to be nonzero. There are four lists in the comparison problem, from the two Hom matrices, the determinant and the composition matrix. Enumerating the choices costs a polynomial in their lengths. For any fixed choice with product $g$ of the selected entries, append $ug=1$ to the equality constraints. Unlike the shared parameter in \eqref{eq:aux}, this substitution works on points over every field, because a product of chosen nonzero entries has a reciprocal in that field. Kayal's fixed-variable theorem \cite[Theorem 6.1.1]{Kayal} now decides the existence of a base-field slice matrix. For any successful rational $P$ the strict geometric lifts form a translate of the connected group of units of $E_S$. Lemma~\ref{lem:torsor} gives a rational lift.

This proof also explains exactly why we use the extra parameter $z$ for the component computation. The open charts obtained by choosing entries can overlap and give several copies of a single component. A disjoint sum of their cycle counts would count these copies separately. Equation \eqref{eq:aux} has one irreducible preimage for each component. This supplies the full cycle table, including lengths that contribute no new degrees to \eqref{eq:profile}.

\section{Realizing the sets of extension degrees}\label{sec:realize}

The examples in this section need only finite \'etale algebras and elementary linear algebra. We give the construction independently of the complexity bounds. For a finite set with a permutation, its restriction to degree $j$ means the same set with the $j$th power of the permutation. Two such sets are isomorphic if there is a bijection intertwining the permutations.

\subsection{From permutations to matrix lists}

Let $\Omega$ be a finite set of size $n\ge3$ with permutation $\sigma$. Put
\[
             A_\Omega=\prod_{\text{cycles }C\text{ of }\sigma} k_{|C|}.
\]
The geometric points of its spectrum are the set $\Omega$ with Frobenius $\sigma$, up to relabeling. These points are the unital $k$-algebra homomorphisms $A_\Omega\to\kk$, each factoring through one of the field projections. This is the finite-field case of the equivalence between finite \'etale schemes and finite Galois sets \cite[Tag 03QR]{Stacks}. In particular $A_\Omega\otimes_k k_j$ is determined up to isomorphism by the cycle lengths of $\sigma^j$.

Let $V_\Omega$ be the kernel of the trace of multiplication on $A_\Omega$. Over $\kk$ the algebra splits as $\kk^n$ with componentwise multiplication and the trace becomes $\sum_i x_i$. In particular it has rank one even when $p\mid n$. Take an arbitrary basis $v_1,\ldots,v_{n-1}$ of $V_\Omega$ and an arbitrary basis of $A_\Omega$. Form the list
\[
              S_\Omega=(L_{v_1},\ldots,L_{v_{n-1}})
\]
of multiplication matrices on $A_\Omega$. Changing either basis does not change its ordinary equivalence class.

\begin{prop}\label{prop:frame}
For sets $\Omega,\Lambda$ of size $n\ge3$ with permutations $\sigma,\tau$,
\[
       j\in\cD(S_\Omega,S_\Lambda)
       \quad\Longleftrightarrow\quad
       \sigma^j\text{ and }\tau^j\text{ are conjugate}.
\]
In fact the component set of the transporter identifies with the bijections $\Omega\to\Lambda$, with Frobenius sending $\beta$ to $\tau\beta\sigma^{-1}$.
\end{prop}
\begin{proof}
An isomorphism of the two algebras after extension carries the trace kernel to the trace kernel and conjugates multiplication, yielding a solution. For the converse, over $\kk$ the multiplication pencil on $V_\Omega$ is diagonal with diagonal forms
\[
       \ell_i(x)=x_i\big|_{\sum x_i=0},\qquad i\in\Omega.
\]
Any $n-1$ of these forms are independent and their only relation up to scalar is $\sum_i\ell_i=0$. Since $n\ge3$, the forms are nonzero and pairwise nonproportional. The determinant polynomial of the pencil is $\prod_i\ell_i$. A transporter identifies the two determinant polynomials under an invertible linear substitution up to a nonzero scalar. This is a polynomial identity, regardless of the number of points in the ground field. Unique factorization identifies the two sets of projective linear factors. A $k_j$-defined substitution gives a bijection commuting with $F^j$. This proves necessity.

To check the more precise component assertion, in coordinates on the slice coefficients equation \eqref{eq:action} induces the substitution $P^{\mathsf T}$ from target coefficients to source coefficients. Pullback thus sends source linear factors to target factors. Every bijection occurs by permuting the split algebra factors. Fix one such bijection. Any substitution inducing it pulls back the forms to nonzero scalar multiples of the prescribed forms. The unique relation with all coefficients one forces these scalars to coincide. Conversely a common nonzero scaling can be absorbed in a row change. Thus the projected transporter has for each bijection exactly one punctured line of matrices. The lines are disjoint in $\G_{n-1}$ and relatively closed there. There are finitely many, so they are also relatively open and give the connected components. Applying Frobenius to the pullback relation gives $\beta\mapsto\tau\beta\sigma^{-1}$. Lemma~\ref{lem:projection} transfers the description to the full transporter.
\end{proof}

\begin{cor}\label{cor:centralizer}
If $\sigma^j,\tau^j$ have the same cycle counts $m_r(j)$ of lengths $r$, the number of components fixed by $F^j$ is
\[
                   \prod_r r^{m_r(j)}m_r(j)! .
\]
Otherwise it is zero.
\end{cor}
\begin{proof}
Match cycles of each common length by a bijection and choose an origin in each matched cycle. These are precisely the intertwining bijections.
\end{proof}

\subsection{A finite construction for an arbitrary union}

Write $C_e$ for an $e$-cycle and $e C_1$ for $e$ fixed points. Products of permutation sets below use the diagonal action. Expand the formal expression
\begin{equation}\label{eq:product}
                     \prod_{i=1}^t (C_{e_i}-e_i C_1)
\end{equation}
by distributivity. Let $\Omega_+$ be the disjoint union of the positive terms and $\Omega_-$ that of the negative terms, retaining multiplicities and placing each copy on the side determined by its sign. Each sign has $2^{t-1}$ choices of factors, each contributing $\prod_i e_i$ points.

\begin{lem}
The restrictions of $\Omega_+$ and $\Omega_-$ to degree $j$ are isomorphic exactly when some $e_i$ divides $j$.
\end{lem}
\begin{proof}
If $e_i\mid j$, both choices in the $i$th factor become $e_i$ fixed points. Pair terms that differ in just this choice to obtain an isomorphism of the disjoint unions. If no $e_i$ divides $j$, the difference of the two fixed-point counts for the $j$th power is $\prod_i(-e_i)$, nonzero in the integers. This follows since fixed-point counts are additive under disjoint union and multiplicative under Cartesian product. Hence no intertwining bijection exists.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:realization}]
For a list of integers greater than one use \eqref{eq:product}. Add the same fixed points to the two sets if needed to make their common size at least three. Apply Proposition~\ref{prop:frame}. If the union contains $1$ use identical tensors. For the empty union use the zero and a nonzero scalar tensor in format $1\times1\times1$. Necessity follows from \eqref{eq:profile} for every individual format.
\end{proof}

\subsection{The two coprime degrees revisited}

For $e_1=2,e_2=3$, the product $C_2\times C_3$ is a single six-cycle. Formula \eqref{eq:product} gives types $(6,1^6)$ and $(3^2,2^3)$, exactly the field products of the introduction. The following table records more than membership.
\begin{center}
\begin{tabular}{@{}cllr@{}}
\toprule
$\gcd(j,6)$ & Source type at $j$ & Target type at $j$ & Fixed components\\
\midrule
1 & $(6,1^6)$ & $(3^2,2^3)$ & $0$\\
2 & $(3^2,1^6)$ & $(3^2,1^6)$ & $3^2\,2!\,6!$\\
3 & $(2^3,1^6)$ & $(2^3,1^6)$ & $2^3\,3!\,6!$\\
6 & $(1^{12})$ & $(1^{12})$ & $12!$\\
\bottomrule
\end{tabular}
\end{center}
Here $F^6$ acts trivially on the component set. Inverting the counts gives $c_2=6480$, $c_3=11520$, and
\[
                  c_6=(12!-12960-34560)/6=79825680.
\]
Thus length six is visible in the cycle table but redundant in the minimal description of the extension set. The example also shows why the bound in Theorem~\ref{th:main} is stated at fixed $m$. With $m=n-1$ the transporter of these trace pencils has $n!$ geometric connected components.

\section{How many points does the construction require?}\label{sec:optimal}

Proposition~\ref{prop:frame} separates an arithmetic question from the geometry of tensor equivalence. Given a set $D$ of degrees, how small can two permutation sets be if their restrictions are isomorphic precisely in degrees $j\in D$? We solve this problem in terms of a finite integer optimization and evaluate the optimum explicitly for two families. This also determines the least format among the trace-hyperplane lists of Proposition~\ref{prop:frame}. We make no optimality assertion for other tensors.

Throughout this section $D$ is a nonempty proper finite union of sets of positive multiples. Delete redundant generators and write
\begin{equation}\label{eq:minantichain}
     D=\bigcup_{e\in E}e\N,\qquad L=\lcm_{e\in E} e .
\end{equation}
Thus $E$ is an antichain under divisibility and each $e>1$. Let $\nu(D)$ be the least common size of two permutation sets giving $D$. The least size for the construction of Proposition~\ref{prop:frame} is $\max(3,\nu(D))$, since one can add the same fixed points on both sides without affecting any comparison.

\subsection{Marks and the period of a comparison}

For two permutations on sets of the same size let $b_d$ be the number of $d$-cycles on the first set minus the number on the second. The signed fixed-point count, also called a mark, is
\begin{equation}\label{eq:mark}
               f(j)=\sum_{d\mid j} d b_d .
\end{equation}
The support of $b$ is finite and $\sum_d d b_d=0$. The term mark comes from evaluating a finite group set on a subgroup by counting the subgroup's fixed points. For a general account of the table of marks and the mark homomorphism see \cite[Introduction]{MP}. Here only the cyclic case is needed. We derive the facts about these counts directly.

\begin{lem}\label{lem:mark}
The comparison set of the two permutations consists of precisely the degrees $j$ for which $f(ju)=0$ for every $u\ge1$. Conversely any finite integer vector $(b_d)$ with $\sum d b_d=0$ is realized by a pair on
\[
                   \frac12\sum_d d |b_d|
\]
points on each side. This is the minimum for the given vector.
\end{lem}
\begin{proof}
Two permutations are conjugate exactly when their cycle counts agree. These counts determine the fixed-point counts of all powers by \eqref{eq:mark}. Conversely one recovers the number of $m$-cycles from the fixed-point count of the $m$th power by subtracting the contributions of all proper divisors and dividing by $m$. Apply this criterion to the $j$th powers. For the converse construction place $b_d$ copies of $C_d$ on the first side for $b_d>0$ and $-b_d$ copies on the second for $b_d<0$. The weighted zero sum gives equal sizes. Every other realization of this same signed vector simply adds matching cycles.
\end{proof}

A fixed-point equality $f(j)=0$ alone can therefore be misleading. For example, a four-cycle and two transpositions both have zero fixed points. Their squares have different fixed-point counts. The requirement on all multiples has a useful simplification at the maximal failures of the comparison.

\begin{lem}\label{lem:period}
The least positive additive period of the indicator of $D$ is $L$. For any realizing pair, $L$ divides the least common multiple of all its cycle lengths, and in fact divides the least common multiple of the cycle lengths with $b_d\ne0$.
\end{lem}
\begin{proof}
The indicator is periodic modulo $L$. Let $r$ be any positive period. For $e\in E$ put $g=\gcd(e,r)$. Choose a positive integer $i$ with $ie\equiv g\bmod r$, which exists by B\'ezout's identity. Positivity of the arguments and periodicity show $g\in D$. Since $g\mid e$ and $e$ is minimal under divisibility, $g=e$. Thus $e\mid r$ for every generator. For the second assertion the least common multiple of the support of $b$ is a period of $f$, hence also a period for the condition on all multiples in Lemma~\ref{lem:mark}.
\end{proof}

We next show that cycles longer than the period, or involving extraneous primes, cannot improve the extremal problem. Simply dropping those cycles need not give a pair of equal size. Instead we preserve weight while shortening cycles.

\begin{prop}[Reduction to divisors of the period]\label{prop:shorten}
Given any realizing pair for $D$, replace each cycle of length $d$ on either side by $d/g$ cycles of length $g=\gcd(d,L)$. The resulting pair has the same comparison set. Canceling common cycles now gives a realizing pair of no larger size with every length dividing $L$.
\end{prop}
\begin{proof}
Write $f'$ for the mark of the replacement. From \eqref{eq:mark},
\[
                   f'(j)=\sum_{\gcd(d,L)\mid j}d b_d .
\]
Let $R$ be the least common multiple of $L$ and all the original lengths. For $a\mid L$ let $\widehat a$ be the greatest divisor of $R$ satisfying $\gcd(\widehat a,L)=a$. In prime coordinates one keeps the valuation of $a$ when it is below that of $L$, and otherwise takes the full valuation of $R$. Thus
\begin{equation}\label{eq:hat}
              d\mid\widehat a\quad\Longleftrightarrow\quad
              \gcd(d,L)\mid a\qquad(d\mid R).
\end{equation}
In particular $f'(j)=f(\widehat a)$ for $a=\gcd(j,L)$. If $j\in D$, then $\widehat a\in D$ and $f'(j)=0$. The same is true at every multiple of $j$.

For the reverse inclusion suppose $j\notin D$. Choose a divisor $b$ of $L$ maximal under divisibility among failed divisors divisible by $\gcd(j,L)$. Then $\widehat b\notin D$. Every multiple of $\widehat b$ whose greatest common divisor with $R$ strictly exceeds $\widehat b$ belongs to $D$. Indeed any such increase must increase an unsaturated prime valuation of $L$, by the construction of $\widehat b$, and maximality of $b$ now applies. Lemma~\ref{lem:mark} supplies a multiple $w$ of $\widehat b$ with $f(w)\ne0$. It follows that $\gcd(w,R)=\widehat b$, giving $f(\widehat b)\ne0$. Finally $\gcd(\lcm(j,b),L)=b$, since $\gcd(j,L)$ divides $b$. Thus $f'(\lcm(j,b))\ne0$, so the new pair still fails at $j$. Cancellation leaves the signed vector unchanged.
\end{proof}

The last argument uses the maximal failures only. A smaller failed divisor can have zero mark even after shortening, and the proof does not need to detect it locally.

\subsection{An exact finite optimization}

Let $\mathcal B$ denote the set of maximal divisors $b$ of $L$ with $b\notin D$. It is nonempty because $1\notin D$. For coordinates $u_d\in\mathbb Z$ indexed by the divisors of $L$ set
\[
       m_u(a)=\sum_{d\mid a}d u_d,\qquad
       \|u\|_{\mathrm{wt}}=\frac12\sum_{d\mid L}d|u_d|.
\]
The following formula permits a finite search with explicit bounds and no enumeration of permutations.

\begin{thm}\label{th:opt}
The minimum size $\nu(D)$ equals the minimum of $\|u\|_{\mathrm{wt}}$ subject to
\begin{align}
       m_u(a)&=0 &&(a\mid L,\ a\in D),\label{eq:opt1}\\
       m_u(b)&\ne0 &&(b\in\mathcal B).\label{eq:opt2}
\end{align}
In the search one may impose $d|u_d|\le 2^{|E|-1}\prod_{e\in E}e$ on every coordinate. In particular the search terminates. No polynomial-time bound in the binary lengths of the generators is intended.
\end{thm}
\begin{proof}
By Proposition~\ref{prop:shorten} it suffices to consider lengths dividing $L$. Then $f(j)=f(\gcd(j,L))$. Necessity of \eqref{eq:opt1} is immediate. If the mark vanishes at a maximal failed divisor $b$, it vanishes on every multiple, since the greatest common divisor of that multiple with $L$ is either $b$ or a successful divisor. This proves \eqref{eq:opt2}.

Conversely \eqref{eq:opt1} at $L$ gives the weighted zero sum, so Lemma~\ref{lem:mark} produces a pair of the asserted size. For $j\in D$ the mark vanishes at every multiple. For $j\notin D$ choose $b\in\mathcal B$ divisible by $\gcd(j,L)$. The multiple $\lcm(j,b)$ has mark $m_u(b)\ne0$. The comparison set is therefore exactly $D$. The signed product \eqref{eq:product} gives the stated upper bound on the minimum, and each $d|u_d|$ in a minimizer is bounded by the size of one side.
\end{proof}

There is an equivalent formulation using only integer marks $m(a)$ on the divisor lattice. M\"obius inversion gives
\begin{equation}\label{eq:mob}
                d u_d=\sum_{a\mid d}\mu(d/a)m(a).
\end{equation}
Thus the sums on the right must be divisible by $d$, and half the sum of their absolute values is the objective. To avoid taking M\"obius inversion as an additional input, define $\mu(1)=1$ and $\mu(n)=-\sum_{a\mid n,\ a<n}\mu(a)$ for $n>1$. Substitution of the definition of $m_u$ into the right side of \eqref{eq:mob} and reversal of the divisor sums leave only the term $d u_d$.

\subsection{A bound from each maximal failure}

For $b\in\mathcal B$, let
\[
  J_b=\{p\text{ prime}:v_p(b)<v_p(L)\},\qquad
  Q_b=\prod_{p\in J_b} p^{v_p(b)+1},\qquad
  A_b=2^{|J_b|-1}Q_b .
\]
Here $v_p$ is the usual prime valuation. Every $J_b$ is nonempty. One maximal failure determines the cost exactly. Several of them give two-sided estimates.

\begin{thm}\label{th:boundary}
For every $D$ as in \eqref{eq:minantichain},
\[
             \max_{b\in\mathcal B} A_b
                 \ \le\ \nu(D)\ \le\
             \sum_{b\in\mathcal B} A_b .
\]
If $D$ is generated by powers $p_1^{a_1},\ldots,p_t^{a_t}$ of distinct primes, $a_i\ge1$, then
\[
               \nu(D)=2^{t-1}\prod_{i=1}^t p_i^{a_i}.
\]
\end{thm}
\begin{proof}
Use the signed vector $u$ of Theorem~\ref{th:opt}. Fix $b$ and abbreviate $J=J_b$. For a divisor $d$ of $L$ define its excess set
\[
              S(d)=\{p\in J:v_p(d)>v_p(b)\}.
\]
For $S\subseteq J$ put $w_S=\sum_{S(d)=S}d u_d$. Given $T\subseteq J$ increase the valuations of $b$ at primes in $T$ to the corresponding valuations of $L$, obtaining a divisor $b_T$. We have
\[
      \sum_{S\subseteq T} w_S=m_u(b_T)
       =\begin{cases}
           m_u(b) & T=\varnothing,\\
           0 & T\ne\varnothing .
        \end{cases}
\]
The second line holds by maximality. Inclusion-exclusion, or induction on $|T|$, gives $w_S=(-1)^{|S|}m_u(b)$ for every $S$. All terms of $w_J$ have weights divisible by $Q_b$, so $|m_u(b)|\ge Q_b$ by \eqref{eq:opt2}. The triangle inequality now gives
\[
      2\|u\|_{\mathrm{wt}}\ \ge\ \sum_{S\subseteq J}|w_S|
                    =2^{|J|}|m_u(b)|\ \ge\ 2^{|J|}Q_b .
\]
This proves the lower bound simultaneously for all $b$.

For the upper bound, for each $b$ form \eqref{eq:product} on the prime powers $p^{v_p(b)+1}$ for $p\in J_b$. Its mark vanishes unless $\gcd(j,L)$ divides $b$, in which case its mark is $(-1)^{|J_b|}Q_b$. Interchange the two sides if needed so that the nonzero mark is positive. The disjoint sum of these pairs over $\mathcal B$ has positive mark at every failed degree and zero mark at every successful degree. In particular there is no cancellation at any failed degree. Lemma~\ref{lem:mark} proves the required upper bound.

In the stated prime-power case the only maximal failed divisor is $b=\prod_i p_i^{a_i-1}$. The two estimates coincide.
\end{proof}

The two generators $2,3$ of the example in the introduction therefore force twelve points. For $4,9$ the minimum is $72$. Both conclusions are about permutation sets. Adding a trace hyperplane costs one fewer slice than the point count and produces matrices whose order is that point count.

\subsection{One successful generator and balanced partitions}

The other extremal case has one successful generator, which may have many prime factors. Ignoring their interaction can overestimate the necessary size. For $e>1$ write
\[
       e=\prod_{i=1}^r q_i,\qquad q_i=p_i^{a_i}
\]
with the $p_i$ distinct and $a_i\ge1$. Define the minimum larger load in a two-part partition by
\[
 B(e)=\min_{I\subseteq\{1,\ldots,r\}}
      \max\left\{\sum_{i\in I}q_i,\ 
                   \sum_{i\notin I}q_i\right\}.
\]

\begin{thm}\label{th:partition}
For a single generator one has $\nu(e\N)=B(e)$.
\end{thm}
\begin{proof}
In any realization the least common multiple of all cycle lengths is divisible by $e$, by Lemma~\ref{lem:period}. For each $i$ assign the full prime power $q_i$ to one cycle on one side whose length is divisible by $q_i$. A cycle receiving several prime powers has length at least their product since the primes differ. The product is at least their sum when there are at least two, by $ab\ge a+b$ for $a,b\ge2$ and induction. A cycle receiving one assignment has length at least that assignment. Thus on each side the size bounds the sum of the assignments to it. This proves the lower bound.

For the reverse inequality choose a minimizing partition. Put a cycle of length $q_i$ on the side to which $i$ belongs and pad the shorter side with fixed points. At degree $j$ that cycle becomes $\gcd(q_i,j)$ cycles of length $q_i/\gcd(q_i,j)$. If this length exceeds one, it is a power of $p_i$ and cannot occur on the other side, which has cycles supported on different primes. Therefore the powers can be conjugate only when $q_i\mid j$ for all $i$. In that case both powers are the identity.
\end{proof}

For $e=30$ the partition $5=2+3$ gives $\nu(30\N)=5$. In contrast $\nu(2\N\cup3\N\cup5\N)=120$ by Theorem~\ref{th:boundary}. The two examples have the same least period. They differ in whether divisibility by the three primes is required simultaneously or individually.

\begin{ex}[Three overlapping generators]\label{ex:overlap}
For $E=\{6,10,15\}$ we have $L=30$ and $\mathcal B=\{2,3,5\}$. Theorem~\ref{th:boundary} gives $30\le\nu(D)\le62$. To see the interaction among the three constraints, a signed vector on the divisor lattice can be tested using the four free marks $m(1),m(2),m(3),m(5)$. All the remaining marks are zero. In particular the conditions for the composite cycle lengths include
\begin{align*}
       6u_6&=m(1)-m(2)-m(3),\\
       10u_{10}&=m(1)-m(2)-m(5),\\
       15u_{15}&=m(1)-m(3)-m(5),\\
       30u_{30}&=-m(1)+m(2)+m(3)+m(5).
\end{align*}
In fact $\nu(D)=31$. For the upper bound take the marks
\[
          (m(1),m(2),m(3),m(5))=(-1,15,-10,-6).
\]
In the length order $1,2,3,5,6,10,15,30$ the signed numbers of cycles are
\[
                  (-1,8,-3,-1,-1,-1,1,0).
\]
The first side has eight transpositions and a 15-cycle. The second has one fixed point, three 3-cycles, and cycles of lengths $5,6,10$. Each has size 31.

For the lower bound assume size 30 is possible and use the shortened vector of Theorem~\ref{th:opt}. At $b=2$ the inequalities proving Theorem~\ref{th:boundary} must be equalities. Swap sides so $m(2)=15$. The four excess sets at the primes 3 and 5 have weighted sums $15,-15,-15,15$, respectively, for $\varnothing,\{3\},\{5\},\{3,5\}$. Equality in the triangle inequality forces all nonzero terms in each group to have its sign. In particular $m(1)\ge0$, $u_6,u_{10}\le0$ and $u_{30}=0$, the last because a positive term of weight 30 would exceed 15. The equations above give $m(1)=15+m(3)+m(5)$, $6u_6=m(5)$ and $10u_{10}=m(3)$. But $m(3)$ is a nonzero multiple of 10 and $m(5)$ a nonzero multiple of 6 by the same excess-set proof at $b=3,5$. Their signs force $m(1)\le15-10-6<0$, a contradiction.
\end{ex}

\section{What a witness reveals}\label{sec:search}

Our comparison algorithm returns cycle counts without producing a point of any nonempty component. In the trace-hyperplane family the distinction between these tasks can be expressed as a precise reduction. Fix an integer $n\ge3$. Consider the promise problem whose input is a monic squarefree polynomial of degree $n$ over an explicitly presented finite field $k$, promised to split completely over $k$. The requested output is its list of roots. We use a search oracle that, on equivalent tensors over $k$, returns one triple satisfying \eqref{eq:action}. Its behavior on inequivalent tensors will play no role.

\begin{thm}\label{th:search}
A single call to the witness oracle on a pair of $(n-1)$-slice lists of $n\times n$ matrices, together with deterministic time polynomial in $n$ and $\log q$, suffices for the promised root problem. One may use just the row transformation of any valid witness. For $n=3$ this yields a reduction from square-root extraction on nonzero squares over fields of odd characteristic to finding witnesses in format $2\times3\times3$.
\end{thm}

\subsection{Recovering characters from a row}

Let $A$ be a split finite \'etale algebra of dimension $n$ over $k$. No splitting is supplied. Write $V=\ker\Tr_{A/k}$ and let $L_v$ denote multiplication by $v$. A row functional $h\in A^*$ is given in an arbitrary input basis, and we can compute $h L_v$ in that basis. Consider the linear mapping
\[
              V\longrightarrow A^*,\qquad v\longmapsto h L_v.
\]

\begin{lem}\label{lem:character}
For $n\ge3$ and $h\ne0$, this map has rank one if and only if $h$ is a nonzero multiple of a character $A\to k$, meaning a unital algebra homomorphism. In that case $h(1)\ne0$ and the character is $h/h(1)$.
\end{lem}
\begin{proof}
Choose split coordinates for the proof. If $h=(h_1,\ldots,h_n)$ then $hL_v=(h_1v_1,\ldots,h_nv_n)$. The rank is the dimension of the span of the coordinate forms on $V$ for indices with $h_i\ne0$. Any two are independent, since their only joint relation with the other forms is generated by $\sum_i\ell_i=0$ and $n\ge3$. Each form is nonzero. Thus the rank is one precisely when the support is a singleton. These are the multiples of the coordinate projections, which are exactly the characters of $k^n$.
\end{proof}

This test uses all the multiplications by elements of $V$. It never selects an invertible element of $V$. Such an element need not exist. Over $\F_2$ every unit of $\F_2^n$ has all coordinates one, and for odd $n$ its trace is one.

\begin{proof}[Proof of Theorem~\ref{th:search}]
Given $f$, construct the algebra $A=k[t]/(f)$ in the power basis and the split algebra $A_0=k^n$ in the standard coordinate basis. Multiplication in $A$ is computed by reduction modulo the monic polynomial $f$. Find the trace of each basis multiplication and compute a basis of the kernel by linear algebra. Form the trace-hyperplane lists $S$ of $A$ and $T$ of $A_0$. By the promise, the algebras are isomorphic by the Chinese remainder theorem. Hence these lists are equivalent without knowing the isomorphism.

Let $X,Y,P$ be any oracle answer. The matrices $T_i$ are diagonal. For the $j$th row $h_j$ of $X$ and the $j$th row $g_j$ of $Y$, equation \eqref{eq:action} gives
\[
       h_j (P S)_i=(T_i)_{jj}g_j\qquad(1\le i\le n-1).
\]
As $P$ is invertible, the left hand sides span the image of $v\mapsto h_jL_v$ for $v\in V$. This image is contained in the line of $g_j$ and has dimension one because $h_j$ is nonzero and every coordinate form restricts nontrivially to $V$. Lemma~\ref{lem:character} supplies the character $h_j/h_j(1)$. Distinct rows give distinct characters since $X$ is invertible. Therefore
\begin{equation}\label{eq:roots}
                 \left\{\frac{h_j(t\bmod f)}{h_j(1)}:1\le j\le n\right\}
\end{equation}
is the full set of roots, obtainable from $X$ alone. All steps other than the oracle call use polynomially many field operations on data of polynomial size. Finally, for a nonzero square $b$ in odd characteristic, $f=t(t^2-b)$ is split and squarefree, and either nonzero output in \eqref{eq:roots} is a square root of $b$.
\end{proof}

\begin{ex}[An input independent of the square root]
For $f=t^3-bt$ the power basis $1,t,t^2$ gives
\[
       L_t=\begin{pmatrix}
              0&0&0\\1&0&b\\0&1&0
            \end{pmatrix},
       \qquad
       L_{t^2}=\begin{pmatrix}
              0&0&0\\0&b&0\\1&0&b
            \end{pmatrix}.
\]
The trace functional has row $(3,0,2b)$. A basis of $V$ is $t,2b-3t^2$ in every odd characteristic, including three. Thus the two input slices can be taken as $L_t$ and $2bI-3L_{t^2}$. The target consists of the diagonal matrices with diagonals $(1,0,-1)$ and $(0,1,-1)$. No choice of sign of the desired root occurs in either list. If $w^2=b$, the three projective rows forced on the output have representatives
\[
             (1,0,0),\qquad (1,w,b),\qquad (1,-w,b).
\]
The row normalization in \eqref{eq:roots} eliminates the output scaling. Permuting rows only changes the order of the roots.
\end{ex}

\subsection{The reverse construction on this promise family}

For the specific inputs of Theorem~\ref{th:search}, all roots suffice to compute a full witness. If the roots in an arbitrary order are $r_1,\ldots,r_n$, let
\[
   M=(r_i^{j-1})_{1\le i,j\le n}
\]
with the zeroth power equal to one. This is the matrix of the evaluation isomorphism $A\to k^n$. Its determinant is nonzero by the Vandermonde formula. If $v_\ell$ is the chosen source basis of $V$ and $w_i$ is the chosen target basis, solve
\[
                  w_i=\sum_\ell P_{i\ell} M v_\ell .
\]
Both families are bases of the same trace hyperplane, so $P$ is invertible. As $M L_v=L_{M v} M$, the triple $(M,M,P)$ is the required witness. We obtain deterministic equivalence for this specified family of promise instances. We do not conclude that witnesses for arbitrary fixed-slice instances reduce to the same root problem.

The computational models in the literature on root finding differ in the data supplied to the algorithm. Sze \cite{Sze} studies square-root extraction without a supplied quadratic nonresidue, with fast bounds in particular cases. Guo \cite{Guo} studies deterministic factoring of split reductions with an integral lift and group hypotheses, under the generalized Riemann hypothesis. Altman \cite{Altman} studies amortization over reductions of one integral polynomial at many primes. Our statements concern a single given finite field and a split polynomial over that field, without data from a lift.

The result is compatible with deterministic strict module comparison. If the small change $P$ has already been chosen over $k$, solving for the two remaining changes is a module task. The reduction puts the choice of $P$ into the input-output relation. In particular it supplies no unconditional time lower bound. For the special case $n=3$, the restriction to odd characteristic in the square-root application is essential to the squarefreeness of the displayed polynomial.

\subsection{Why enumerating the algebra factors is unnecessary}

A related distinction already appears in Theorem~\ref{th:algebra}. On the affine scheme $\Spec k[t]/(f)$ for a monic squarefree polynomial $f$, the component algebra is the entire input ring. Passing to a multiplication table costs only polynomial division. An algorithm that also returned primitive idempotents over the base field would split the polynomial into its distinct irreducible factors. Indeed if $\epsilon$ is one of those idempotents then
\[
                         \gcd(f,1-\epsilon)
\]
is the corresponding factor, by reduction modulo every irreducible divisor of $f$. Here any polynomial representative of $\epsilon$ gives the same gcd. Conversely the Chinese remainder theorem computes these primitive idempotents from the factorization.

For a univariate polynomial with repeated factors there is a direct test of the cycle formula. If $f=\prod_i g_i^{a_i}$ with distinct monic irreducibles $g_i$, the geometric components come in cycles of lengths $\deg g_i$. The integer number of fixed components under $F^j$ is therefore
\begin{equation}\label{eq:gcd}
            \deg\gcd(f,t^{q^j}-t)=\sum_{\deg g_i\mid j}\deg g_i .
\end{equation}
The derivative of $t^{q^j}-t$ is $-1$, so each common root contributes once regardless of the multiplicities $a_i$. Repeated powering modulo $f$ computes the gcd in time polynomial in $j$, $\deg f$ and $\log q$. Equation \eqref{eq:ideal} extends the fixed-point calculation to schemes of positive dimension without first finding their irreducible factors.

For clarity, a single rational point of a finite \'etale scheme is a much smaller output than a list of all primitive idempotents. Even this smaller point request includes finding a root of a polynomial promised to have a linear factor. The component algorithm avoids it because it can test the dimension of a quotient without producing any homomorphism from that quotient to $k$.

\section{Computing the component group and its action}\label{sec:hopf}

The cycle counts use only the underlying finite permutation set of components. The projected transporter also carries composition. This section shows how to retain that information over the ground field. The auxiliary variables of \eqref{eq:aux} need not have compatible choices under multiplication. We use an incidence scheme for each operation and invert a map between finite-dimensional vector spaces. There is no choice of a section of a map of varieties.

\subsection{The intended finite objects}

For a list $S$, let
\[
        H_S=\cT(S,S)_{\mathrm{red}},\qquad
        \Gamma_S=\piz(H_S\otimes_k\kk).
\]
The second object is a finite group, with product of components induced by group multiplication. It carries the automorphism induced by $F$. For two lists define
\[
                \Pi_{ST}=\piz(\cT(S,T)\otimes_k\kk).
\]
If nonempty, $\Pi_{ST}$ is a set with commuting free transitive actions, on the left by $\Gamma_T$ and on the right by $\Gamma_S$. Indeed after choosing one geometric transporter, translation identifies the corresponding component sets. This observation also proves the asserted freeness on components, even when the geometric stabilizer has positive dimension. The two actions are compatible with Frobenius. No choice of a base point is part of this data.

If $\Pi$ is a finite set with a permutation $F$, put
\[
          A(\Pi)=\{v\colon\Pi\to\kk:v(Fx)=v(x)^q\text{ for all }x\}.
\]
This is an algebra under pointwise operations. Choosing one representative of each orbit identifies it with $\prod_C k_{|C|}$. The scalar extension to $\kk$ is the full ring of functions on the set. To see this for a cycle of length $e$, use the $e$ embeddings of $k_e$ into $\kk$ and separability of that extension. The multiplication table of $A(\Pi)$ is an intrinsic representation of the permutation set over $k$. It need not label any geometric point. An equivariant map $f\colon\Pi\to\Pi'$ induces the algebra homomorphism $f^*:A(\Pi')\to A(\Pi)$ by substitution.

These constructions realize an equivalence between finite sets with permutation and the opposite of finite \'etale algebras over $k$. We use its elementary description rather than an effective splitting theorem. In particular
\begin{equation}\label{eq:tensor}
          A(\Pi\times\Pi')=A(\Pi)\otimes_k A(\Pi')
\end{equation}
canonically by the product of pullbacks. Both sides become the full algebra of functions on the product over $\kk$, which proves the claim over $k$. A group structure on $\Pi$ therefore gives three linear maps on its algebra,
\[
    \Delta_A:A\longrightarrow A\otimes A,\qquad
    \epsilon_A:A\longrightarrow k,\qquad
    \iota_A:A\longrightarrow A .
\]
They are pullbacks of multiplication, the identity element and inversion. Together with the algebra structure these are the maps of its commutative Hopf algebra, as in \cite[pp.~34--36]{Milne}. Commutativity here concerns pointwise multiplication of functions. The group itself need not commute, and the asymmetry of $\Delta_A$ records this.

\begin{thm}[Effective composition]\label{th:composition}
For fixed $m$, given a finite family of lists of the same format, there is a deterministic polynomial-time algorithm that returns the following data over $k$.
\begin{enumerate}
\item For each pair $S,T$, a multiplication table for $A_{ST}=A(\Pi_{ST})$ and the matrix of the $q$-power map.
\item For each triple $S,T,U$, the matrix of the pullback
\begin{equation}\label{eq:compose}
    A_{SU}\longrightarrow A_{TU}\otimes_k A_{ST},\qquad
             v\longmapsto\big((y,x)\longmapsto v(yx)\big).
\end{equation}
\item The inversion pullbacks $A_{TS}\to A_{ST}$ and the identity evaluations $A_{SS}\to k$.
\end{enumerate}
Here polynomial time is in the list count, matrix dimensions and $\log q$, with the input convention of Theorem~\ref{th:main}. In particular the output includes the Hopf algebra of each component group and the two action maps for every nonempty transporter. No point of an auxiliary fiber or of a transporter has to be constructed.
\end{thm}

\subsection{Pullbacks from an affine presentation}

We first give a computational lemma for use with Theorem~\ref{th:algebra}. It is helpful to distinguish the original scheme from its reduction. A map of given schemes is enough for the calculation. We will construct such maps even when the groups and translations used to identify components are discussed only on reduced geometric loci.

\begin{lem}\label{lem:algmap}
Let $X,Y$ be affine schemes given by equations with bounded numbers of coordinates. Suppose a morphism $f:X\to Y$ is specified by polynomial representatives of the target coordinates. Given the outputs in Theorem~\ref{th:algebra} with representatives, the matrix of $f^*:\cC(Y)\to\cC(X)$ can be computed deterministically in polynomial bit time in the equation and map degrees, list sizes and $\log q$.
\end{lem}
\begin{proof}
Over $\kk$ the image of a connected subset is connected. The pullback of a component idempotent is therefore the sum of the component idempotents lying over it. This equality holds in the full geometric coordinate ring, since a pulled-back idempotent is still idempotent and its geometric values determine it uniquely. By scalar descent, $f^*$ maps the stated subalgebras into each other. Substitute the coordinate representatives in the output basis of $\cC(Y)$ and express the resulting classes in the basis of $\cC(X)$ by the relation calculation in Section~\ref{sec:algebra}. The substituted degrees are bounded by the product of the original representative bound and the map degree. The number of variables is bounded, so substitution and the linear systems have polynomial size.
\end{proof}

In particular if $f$ induces a bijection on components we can invert $f^*$ by Gaussian elimination. This is a statement about a finite table and does not assert that $f$ is an isomorphism of schemes. A morphism inducing the desired bijection may even lack a rational point above a rational point of its target.

Here is a product version with no additional call to the component algorithm. For two finite type affine schemes over $k$,
\begin{equation}\label{eq:productcomp}
         \cC(X\times Y)\simeq\cC(X)\otimes_k\cC(Y).
\end{equation}
One can see directly that the geometric components of $X\times Y$ are the products of components. Over the algebraically closed field a product of two nonempty connected varieties is connected. For example, fix a closed point $x_0$ in one factor and consider $\{x_0\}\times Y$ and the fibers $X\times\{y\}$ over all closed points of $Y$. They are connected, each fiber meets the first set, and their union contains every closed point of the product. The union is dense since nonempty opens in varieties over an algebraically closed field contain closed points. Its closure is connected. Passing to reduced structures leaves this argument unchanged. Now \eqref{eq:productcomp} follows by taking functions as in \eqref{eq:tensor}. Representatives of a tensor-product basis are the products of the two basis representatives in disjoint variables.

\subsection{The scheme of composable auxiliary data}

For each ordered pair use $X_{ST}$ from \eqref{eq:aux}. A preliminary rejection means that there are no geometric solutions, and we may take the empty scheme. For $ab=0$ use the inverse equation for the determinant on $\G_m$ and leave the auxiliary coordinate $z$ free. Write $P_x$ for the projected matrix in $X_{ST}$, $P_y$ in $X_{TU}$, and $P_w$ in $X_{SU}$. Define $Z_{STU}$ inside the product of these three schemes by
\begin{equation}\label{eq:incidence}
                              P_w=P_yP_x .
\end{equation}
Let $\alpha$ be projection to the two composable inputs in the order $(y,x)$, and $\beta$ projection to the output $w$. Both are polynomial coordinate maps to the specified schemes.

\begin{lem}\label{lem:incidence}
The map $\alpha$ induces a bijection on geometric components. Under that bijection and those of Proposition~\ref{prop:reduction} and Lemma~\ref{lem:projection}, $\beta$ induces composition of components of full transporters.
\end{lem}
\begin{proof}
If either geometric input is empty the assertion is immediate. Otherwise the product of two projected matrices belongs to the projected transporter $\cP(S,U)$, because there exist geometric lifts and their product is a lift of that matrix. Fix two geometric components $Y_1\subset\cP(T,U)$ and $Y_2\subset\cP(S,T)$. The reduced preimage in $Z_{STU}$ of the product $Y_1\times Y_2$ identifies with the open subset of
\[
                 Y_1\times Y_2\times\A^3
\]
where the three open-test polynomials are nonzero. The three affine coordinates are the auxiliary choices $z_y,z_x,z_w$. The three reciprocal coordinates are determined. In the last test substitute $P_yP_x$ for $P_w$. The equality follows by localization and the equality of the two reduced geometric point sets. For each pair $(P_y,P_x)$ each of the three tests is a nonzero polynomial in its own variable. Thus the open subset is nonempty. Since $Y_1,Y_2$ are irreducible over an algebraically closed field, their product is irreducible, and so is the displayed open subset. The preimages for different pairs are open and closed and partition the locus. This proves the bijection for $\alpha$.

The projection of a product of lifts is exactly the product of the projections. Equation \eqref{eq:incidence} and the component bijections for individual transporters therefore identify the component of $\beta$ with the component of the product. All maps are equivariant because the incidence equations are over $k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:composition}]
Compute the individual algebras and representative bases from $X_{ST}$ as before. For composition form $Z_{STU}$ and compute the two pullbacks in Lemma~\ref{lem:algmap}, using \eqref{eq:productcomp} for the source of $\alpha^*$. The answer is the linear map
\[
                (\alpha^*)^{-1}\circ\beta^* .
\]
It exists by Lemma~\ref{lem:incidence}. If either input is empty the target tensor product is the zero algebra and there is a unique such map.

For inversion use the closed incidence conditions $P_wP_x=P_xP_w=I_m$ on $X_{ST}\times X_{TS}$. The same argument gives a nonempty open of the input projected component times $\A^2$, since the inverse on $\G_m$ is regular. The first projection induces an isomorphism on component algebras, and the second supplies the desired map after inverting that isomorphism.

For the identity take the closed subscheme of $X_{SS}$ defined by $P_x=I_m$. Its reduction over $\kk$ is a nonempty open of the affine line. Its component algebra has dimension one, and the linear map carrying its unit to $1\in k$ identifies it with $k$. The pullback to this algebra is the desired evaluation. There need not be a ground-field auxiliary choice over $I_m$.

All the incidences have at most $3(m^2+2)$ variables and polynomially bounded degrees and equation counts. There are at most cubically many triples in the number of input lists. The asserted time bound follows. The structure identities, including associativity, follow from the corresponding identities on geometric component sets. They are identities of matrices over $k$ because scalar extension to $\kk$ is faithful.
\end{proof}

The argument also applies to the simultaneous arrow changes in Corollary~\ref{cor:quiver} for a common fixed diagram and common allowed subgroup. It uses connected strict stabilizers and an auxiliary presentation whose geometric fibers arise by avoiding nonzero univariate polynomials.

\section{Calculations with the finite component tables}\label{sec:finitecalc}

The data in Theorem~\ref{th:composition} allow arithmetic with finite groups without labeling their geometric elements. This section gives algorithms for equations on components, orbit counts and restrictions to intermediate fields. We distinguish these calculations from the lifting of equations between actual transporters. An equation between component labels can hold even when chosen representatives fail to satisfy the equation exactly.

\subsection{Equations on a bounded number of component variables}

Suppose the component variables $x_1,\ldots,x_t$ take values in sets $\Pi_1,\ldots,\Pi_t$ of the form $\Pi_{ST}$, with the possibility $S=T$. A typed expression is formed from these variables, identities, defined compositions, inverses and powers of Frobenius. Compositions must have matching endpoints. A system consists of equalities or inequalities of two expressions with the same target set. We allow a directed acyclic description of expressions, so that repeated subexpressions may be shared. Indices of Frobenius powers are nonnegative binary integers.

\begin{thm}\label{th:equations}
For fixed $m,t$ one can deterministically compute the number of geometric solutions of such a system and the entire cycle table of $F$ on the solution set in time polynomial in the list data and the expression description. The same holds with any Boolean combination of the conditions. In particular one can count solutions fixed by any binary-specified power $F^j$.
\end{thm}
\begin{proof}
Put $B=\bigotimes_{i=1}^t A(\Pi_i)$. Its dimension is polynomial for fixed $t$. Treat an empty input separately. Represent an expression taking values in $\Pi$ by the pullback $\theta:A(\Pi)\to B$. For a variable the map inserts its argument in the appropriate tensor position, placing units elsewhere. For an identity use the counit followed by the scalar inclusion. An inverse uses the inversion matrix. A Frobenius index $j$ uses the $j$th matrix power of the $q$-power map on the target algebra, by \eqref{eq:ideal} and the pointwise description preceding it. Binary matrix powering is sufficient.

If the composable expressions are represented by $\theta_1,\theta_2$, first take the pullback of composition as in \eqref{eq:compose}, then apply $\theta_1\otimes\theta_2$, and finally multiply the two factors of $B$. The multiplication is necessary because the two expressions are evaluated at the same tuple of input variables. On the split algebra over $\kk$ this is pointwise pullback along the diagonal. The rule works also when the same variable occurs in both expressions.

For one equation between expressions with matrices $\theta,\theta'$ form the ideal $I$ of $B$ generated by $(\theta-\theta')(a)$ for $a$ in a basis of the common target algebra. Over $\kk$ the ideal is the span of the slots where the equation fails, because functions on a finite set separate distinct points. Compute the unit $u$ of this ideal by requiring $u\in I$ and $ub=b$ on a basis of $I$. This is a linear system with a unique solution, as can be seen on the product of geometric fields. For $I=0$ take $u=0$. Then $1-u$ is the indicator of the equation. Complement, intersection and union of indicators $e,f$ use respectively $1-e$, $ef$ and $e+f-ef$, valid also in characteristic two. This proves the assertion for Boolean combinations without expanding them.

If $e$ is the resulting indicator, the algebra $eB$ with unit $e$ has one geometric slot for each solution. Compute its dimension by a multiplication matrix. It is stable under $q$th powering, and the procedure of Section~\ref{sec:count} returns its cycle counts. For a prescribed $j$ one can sum $r c_r$ over lengths $r$ dividing $j$ or add the fixedness equations to the system. All the operations use tables of polynomial dimension and polynomially many matrix and ring operations per expression node.
\end{proof}

\begin{cor}\label{cor:groupstats}
Let $\Gamma=\Gamma_S$. At fixed $m$ one can compute, in deterministic polynomial time, the following statistics for the ordinary finite group $\Gamma^{F^j}$ for any positive $j$ in binary.
\begin{enumerate}
\item Its number of elements of every order, its exponent and the size of its center.
\item Its number of conjugacy classes and the number of commuting ordered pairs.
\item The number of fixed components of $\Pi_{ST}$, and the number of orbits of the conjugation action of $\Gamma^{F^j}$ on the solutions of any simultaneous-conjugation-invariant system on a fixed number of its elements.
\end{enumerate}
\end{cor}
\begin{proof}
Let $N=\dim A_{SS}=|\Gamma|$. For each $1\le d\le N$ count the $F^j$-fixed solutions of $x^d=1$. The number of elements of order exactly $d$ follows by subtracting the contributions of its proper divisors. Every element order divides $N$ by Lagrange's theorem. The exponent is the least common multiple of the orders with positive counts.

For the center, compute the indicator of the pairs $(x,y)$ with $x,y$ fixed by $F^j$ and $xy\ne yx$. It lies in $A_{SS}\otimes A_{SS}$. Expand in any basis of the second tensor factor. The support of the ideal generated by its coefficients in the first factor consists of exactly those $x$ admitting such a $y$. Indeed after extension to $\kk$ evaluation at $x$ gives a nonzero function of $y$ exactly when at least one of these coefficients is nonzero at $x$. Exclude these $x$ among the fixed elements. This gives the central count by a linear calculation.

Count commuting pairs by Theorem~\ref{th:equations}. Dividing by the group order yields the number of conjugacy classes, since the sum of stabilizer sizes over each orbit equals the group order. The same argument applies to any stated invariant system by adding one fixed component variable for a conjugating group element and counting the incidences in which it fixes the entire tuple. Counting fixed transporter components is immediate from the table.
\end{proof}

The superscript $F^j$ on a group of components is important. For the actual geometric stabilizer $H_S$ the map
\begin{equation}\label{eq:exact}
        H_S(k_j)\longrightarrow \Gamma_S^{F^j}
\end{equation}
is surjective by Lemma~\ref{lem:torsor}, with kernel $H_S^\circ(k_j)$. Thus the computed finite group is a quotient of the rational stabilizer. In particular the number of components fixed by $F^j$ equals the number of orbits of $H_S^\circ(k_j)$ on rational transporters under the right action. If two rational points lie on the same component then their quotient belongs to $H_S^\circ(k_j)$, and each fixed component has such a point. We have not counted the rational points inside the identity component.

\subsection{Detecting a central series}

A further use of the ideal procedure is to compute the upper central series on geometric components, without requiring Frobenius to fix the individual elements of the group. For a finite group $\Gamma$ write
\[
 Z_0=1,\qquad
 Z_{i+1}=\{g\in\Gamma:[g,h]\in Z_i\text{ for every } h\in\Gamma\},
 \qquad [g,h]=ghg^{-1}h^{-1}.
\]
All $Z_i$ are characteristic, hence Frobenius-stable. The group is nilpotent exactly when $Z_i=\Gamma$ for some $i$.

\begin{prop}\label{prop:central}
Given the output of Theorem~\ref{th:composition}, the indicator of every distinct $Z_i$ and its Frobenius cycle table can be computed in deterministic polynomial time. In particular one can test nilpotence and compute the nilpotency class when finite.
\end{prop}
\begin{proof}
Start with the identity indicator, obtained from the equation $x=1$. Given the indicator $e_i$, pull it back along the commutator map and take its complement in the tensor square. As in the center calculation, the coefficients in the second tensor factor generate an ideal whose support is the set of $g$ admitting $h$ with commutator outside $Z_i$. The complement of the ideal unit is exactly $e_{i+1}$. Equality of successive indicators forces stability. Otherwise the dimension of the algebra supported on the indicated set strictly increases. Thus at most $|\Gamma|+1$ steps suffice. Restrict the multiplication table and $q$-power map to each indicated ideal to compute its cycle table.
\end{proof}

\section{When one extension degree suffices}\label{sec:nilpotent}

The example involving degrees two and three precludes a general greatest common divisor rule. We now prove such a rule for an important class of stabilizers. The argument takes place entirely on the finite set of components. We write $\ell$ for a group-theoretic prime, which may or may not be the characteristic of the ground field.

\begin{thm}\label{th:nil}
Assume the geometric transporter is nonempty and its geometric stabilizer component group $\Gamma_S$ is nilpotent. There is a single positive integer $e$ such that
\[
                  \cD(S,T)=e\N,\qquad e\mid |\Gamma_S|.
\]
Moreover $e$ is the greatest common divisor of all cycle lengths with positive count and itself occurs as a cycle length. In particular if two coprime extension degrees suffice, the lists are already equivalent over $k$.
\end{thm}

\subsection{An affine action of a cyclic group}

For a finite group $G$ let $X$ be a nonempty right $G$-torsor, so that for any $x,y\in X$ there is a unique $g$ with $xg=y$. A permutation $f$ of $X$ will be called affine with linear part $\varphi\in\Aut G$ if
\[
                        f(xg)=f(x)\varphi(g).
\]
After fixing an origin in $X$ this is the permutation $g\mapsto a\varphi(g)$ for a fixed $a\in G$. There are two simple observations that keep track of the torsor structure.
\begin{enumerate}
\item If $X^{f^j}$ is nonempty then it is a right torsor for $G^{\varphi^j}$. Indeed for an $f^j$-fixed $x$, the point $xg$ is fixed exactly when $\varphi^j(g)=g$.
\item Every power of $f$ preserves $X^{f^j}$ and acts affinely there, since the corresponding power of $\varphi$ preserves $G^{\varphi^j}$.
\end{enumerate}
We will also need an elementary coprime fixed-point lemma. The proof avoids any commutativity assumption on the entire $\ell$-group.

\begin{lem}\label{lem:coprime}
Suppose $G$ is an $\ell$-group and an affine permutation $f$ on a $G$-torsor satisfies $f^u=\id$ for some $u$ coprime to $\ell$. Then $f$ has a fixed point.
\end{lem}
\begin{proof}
For abelian $G$ write the operation additively and choose an origin, so $f(g)=a+\varphi(g)$. Choose $b$ with $bu\equiv1\bmod |G|$. For any $g$ consider
\[
                         z=b\sum_{i=0}^{u-1} f^i(g).
\]
Applying $f$ to $z$ adds $a$ after applying $\varphi$ to the sum. Since $bu$ acts as one on $G$, this equals $b\sum_{i=0}^{u-1} f^{i+1}(g)=z$. This establishes the abelian case.

For nonabelian $G$ argue by induction on $|G|$. Its center $Z$ is nontrivial by the class equation and characteristic. The $Z$-orbits form a torsor for $G/Z$, and $f$ induces an affine permutation there whose $u$th power is the identity. By induction one $Z$-orbit is stable. On it $f$ is an affine permutation of a torsor for the abelian group $Z$, so the preceding averaging argument supplies a fixed point.
\end{proof}

\begin{lem}\label{lem:ell}
Let $G$ be an $\ell$-group and $f$ an affine permutation of a $G$-torsor. There is a power $\ell^a$, possibly one, such that $X^{f^j}\ne\varnothing$ precisely for $\ell^a\mid j$. This power divides $|G|$.
\end{lem}
\begin{proof}
If $j=\ell^v u$ with $\ell\nmid u$ and $X^{f^j}$ is nonempty, restrict $f^{\ell^v}$ to that fixed set. It is an affine permutation of a torsor for the $\ell$-group $G^{\varphi^j}$ and its $u$th power acts trivially there. Lemma~\ref{lem:coprime} gives an $f^{\ell^v}$-fixed point in the set. At least one positive $j$ works because $X$ is finite. Take the least successful pure power $\ell^a$. The argument shows it divides every successful $j$, while every multiple works. It divides every cycle length and therefore divides their sum $|X|=|G|$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:nil}]
Take $G=\Gamma_S$, $X=\Pi_{ST}$ and $f=F$. Frobenius is affine with linear part its action on $\Gamma_S$. A finite nilpotent group is a direct product of its Sylow subgroups, each of which is characteristic. To recall why, every proper subgroup $B$ of a nilpotent group has strictly larger normalizer. Choose the first term of the upper central series not contained in $B$. An element of this term outside $B$ normalizes $B$ because its commutators with $B$ lie in the preceding term. On the other hand the normalizer of a Sylow subgroup is self-normalizing, since the Sylow subgroup is the unique Sylow subgroup for that prime inside its normalizer. Thus each Sylow subgroup is normal and unique. Distinct such subgroups commute because their commutators belong to the intersection.

Choose an origin in $X$ and express $f$ as $g\mapsto a\varphi(g)$. In the direct product this acts factor by factor. A power has a fixed point exactly when each factor has a fixed point for that power. By Lemma~\ref{lem:ell} the conditions are divisibility by one power of each prime. Their product $e$ divides $|G|$ and gives precisely the desired set of degrees by Lemma~\ref{lem:torsor}. Every cycle length is a multiple of $e$, and a point fixed by $F^e$ has cycle length dividing $e$. Thus some cycle has length exactly $e$, proving the remaining assertions.
\end{proof}

\subsection{Examples and limitations of the criterion}

When $G$ is abelian, write $f(g)=a+\varphi(g)$. Iteration gives the exact condition
\begin{equation}\label{eq:abel}
       X^{f^j}\ne\varnothing\quad\Longleftrightarrow\quad
       (1+\varphi+\cdots+\varphi^{j-1})a\in(\varphi^j-1)G .
\end{equation}
The order of the class of $a$ in $G/(\varphi-1)G$ divides every successful $j$, as is seen by passing to that quotient. It can strictly underestimate $e$. On $G=\F_2^2$, set
\[
                  f(x,y)=(x+y,y+1).
\]
Its square is $(x,y)\mapsto(x+1,y)$, so $e=4$ whereas the order of the class in the indicated quotient is two. This example concerns the finite affine action and makes no assertion about the smallest tensor exhibiting it. It shows in particular why Theorem~\ref{th:nil} uses the order of the group rather than its exponent.

Conversely a nonnilpotent component group can still give the single-generator set $\N$. For identical lists the identity is a rational witness. For the split trace-hyperplane list of size $n\ge3$ the component group is the full symmetric group on $n$ letters by Proposition~\ref{prop:frame}, and this group is nonnilpotent. Indeed its center is trivial, as an element commuting with every transposition must fix every two-element subset and hence every point. This explains how a nonnilpotent group can occur even when one degree suffices.

\section{Two slices and two independent divisibility tests}\label{sec:pencils}

In the trace-hyperplane family the number of slices grows with the number of permutation points. A different construction keeps exactly two slices and realizes every union of two sets of multiples over suitable finite fields. It uses two distinct projective transformations of the parameter line, one preserving and one exchanging a pair of axes. The construction also gives an explicit example where the finite component group is dihedral and the Frobenius action on it is nontrivial.

Matrix pencils have long been used to analyze equivalence of tensors with one mode of dimension two. For example Chitambar, Miller and Shi \cite{CMS} study the classification of complex $2\otimes m\otimes n$ states by matrix pencils. We need only regular pencils with distinct geometric eigenvalues, so we can give the full argument by factorization of the determinant over the algebraic closure. The arithmetic of descending the transformations to each finite extension is the main issue here.

\subsection{Separable binary pencils}

For a monic separable polynomial $f$ of degree $n$ over $k$, write $M_f$ for multiplication by $t$ on $k[t]/(f)$ in the power basis. Consider the ordered pair
\[
                    S_f=(I_n,-M_f).
\]
The coefficient vector $(X,Y)$ gives the pencil $X I_n-YM_f$ and the determinant
\[
                  D_f(X,Y)=Y^n f(X/Y).
\]
The last expression denotes a homogeneous polynomial, also at $Y=0$. Its geometric zeros are the distinct points $[\alpha:1]$ for roots $\alpha$ of $f$. Write $Z_f$ for this subset of the projective line. For a second such polynomial $g$ put
\[
 \mathcal M(f,g)=\{\gamma\in\operatorname{PGL}_2(\kk):\gamma(Z_f)=Z_g\}.
\]

\begin{lem}\label{lem:pencilproj}
For $n\ge3$ the components of $\cT(S_f,S_g)$ correspond Frobenius-equivariantly to $\mathcal M(f,g)$. A degree $j$ works precisely when such a transformation is defined over $k_j$.
\end{lem}
\begin{proof}
The determinant condition in \eqref{eq:action} says that the pullback of $D_f$ by $P^{\mathsf T}$ is a nonzero multiple of $D_g$. Thus the projectivization of $(P^{\mathsf T})^{-1}$ maps $Z_f$ to $Z_g$. Conversely take any such projectivity and a representing matrix, and form $P$ by this rule. Over $\kk$ the two multiplication operators are diagonalizable, since both polynomials are separable. Thus the source pencil after substitution and the target pencil become diagonal with lists of nonzero linear forms. A linear form on a two-dimensional vector space is determined up to nonzero scalar by its projective zero. The two lists agree up to permutation and individual scalars. Permuting bases in the two large spaces and scaling rows supplies strict equivalence. This proves the characterization of the geometric projection.

An ordered triple of distinct points fixes a projectivity uniquely once its three images are specified, as is seen by carrying the two triples to $(0,1,\infty)$. Thus $\mathcal M(f,g)$ is finite of size at most $n(n-1)(n-2)$. The preimage in the slice group of each projectivity is a punctured line. By the same argument as in Proposition~\ref{prop:frame}, these are the projected components. The correspondence is defined over $k$ and Lemma~\ref{lem:projection} identifies them with the full components. A Frobenius-fixed projective matrix admits a representative over the fixed field by normalizing one nonzero entry to one. The last assertion now follows from Lemma~\ref{lem:torsor}.
\end{proof}

The use of separability here is visible. A determinant with repeated zeros need not record the sizes of the different Jordan blocks. We will only allow repeated factors later when the geometric pencils are explicitly diagonal with prescribed multiplicities.

\subsection{When every comparison is a scaling or an inversion}

Let $n\ge3$ and assume
\begin{equation}\label{eq:pencilchar}
                p\nmid n,\qquad \binom n2\ne0\quad\text{in }k.
\end{equation}
For $a\in k^\times$ abbreviate $S_{t^n-a}$ to $S_a^{(n)}$ in this section. The determinant has zero set $x^n=a$ on the affine line. The two nonvanishing coefficients in \eqref{eq:pencilchar} allow a particularly short proof of rigidity.

\begin{lem}\label{lem:mono}
Every projectivity taking the roots of $x^n=a$ to the roots of $x^n=b$ is exactly one of the following:
\[
          x\longmapsto u x,\qquad u^n=b/a,\qquad\text{or}\qquad
          x\longmapsto v/x,\qquad v^n=ab .
\]
Each of the two families consists of $n$ distinct geometric points.
\end{lem}
\begin{proof}
Write the transformation as $(A x+B)/(C x+D)$ with $AD-BC\ne0$. For each of the $n$ roots of the source equation the polynomial
\[
                  (A x+B)^n-b(C x+D)^n
\]
vanishes. It is not identically zero, since that would make the two linear polynomials proportional over $\kk$. Its degree is at most $n$, so it is a scalar multiple of $x^n-a$. Compare the coefficients of $x$ and $x^2$, both intermediate coefficients since $n\ge3$. By \eqref{eq:pencilchar} we have
\[
                    A B^{n-1}=b C D^{n-1},\qquad
                    A^2 B^{n-2}=b C^2D^{n-2}.
\]
If all entries are nonzero division gives $A/B=C/D$, which is impossible. If $A=0$, then $B,C\ne0$ and the first equality forces $D=0$. If $D=0$ the same equality forces $A=0$. If $B=0$ then $A,D\ne0$ and the first equality forces $C=0$, and conversely. These are precisely the two displayed cases. Substitution gives the conditions on $u,v$, and $p\nmid n$ makes both equations separable.
\end{proof}

In particular the geometric component group of one such pencil consists of the scalings by the $n$th roots of unity and the inversions $x\mapsto v/x$ with $v^n=a^2$. Each inversion has order two and conjugates each scaling to its inverse. The group is the dihedral group of order $2n$. The identification respects composition because the inverse transpose is a group homomorphism.

\subsection{Computing the entire cycle table}

Assume in addition that $n\mid q-1$. Let $o_n(c)$ be the order of $c$ in the cyclic quotient $k^\times/(k^\times)^n$. We recall the relevant finite-field calculation, a special case of Kummer theory \cite[Tag 09I6]{Stacks}.

\begin{lem}\label{lem:kummer}
On the geometric roots of $x^n=c\ne0$, Frobenius has $n/o_n(c)$ cycles, each of length $o_n(c)$. In particular $c$ is an $n$th power in $k_j$ exactly when $o_n(c)\mid j$.
\end{lem}
\begin{proof}
Fix a geometric root $r$. Then $F(r)=r c^{(q-1)/n}$. The scalar $c^{(q-1)/n}$ is an $n$th root of unity in $k$, and the same formula applies to every root. The homomorphism $k^\times\to\mu_n$ given by $c\mapsto c^{(q-1)/n}$ has kernel $(k^\times)^n$ since $k^\times$ is cyclic. All the Frobenius cycles therefore have the stated length.
\end{proof}

\begin{thm}\label{th:pencils}
Under \eqref{eq:pencilchar} and $n\mid q-1$, put
\[
                  r=o_n(b/a),\qquad s=o_n(ab).
\]
For the comparison of $S_a^{(n)}$ and $S_b^{(n)}$ one has
\[
            c_d=\frac n r\,\mathbf 1_{d=r}
                  +\frac n s\,\mathbf 1_{d=s},\qquad
            \cD=r\N\cup s\N.
\]
Conversely, for any two integers $r,s>1$ there are a finite field and such a pair with $n=2\lcm(r,s)$ giving the displayed data.
\end{thm}
\begin{proof}
The two families in Lemma~\ref{lem:mono} are Frobenius-stable separately. Lemma~\ref{lem:kummer} applied to each parameter set, followed by Lemma~\ref{lem:pencilproj}, proves the direct statement, including the case of equal lengths.

For the converse put $L=\lcm(r,s)$ and $n=2L$. Choose a prime $p>n$. Both conditions in \eqref{eq:pencilchar} hold. There exists $f>0$ with $p^f\equiv1\bmod n$ since $p$ is a unit modulo $n$. Take $q=p^f$ and any generator $g$ of $k^\times$. Set
\[
                    a=g^{L/s-L/r},\qquad b=g^{L/s+L/r}.
\]
Then $b/a=g^{n/r}$ and $ab=g^{n/s}$. Their orders in the quotient are $r$ and $s$, respectively. This construction is an existence proof, with no algorithm for selecting the field or a generator required by the comparison theorem.
\end{proof}

The two exponents in this proof account for a parity effect. It is possible to determine the smallest order of a pencil in this family for any prescribed pair of distinct, incomparable minimal degrees.

\begin{prop}\label{prop:parity}
Suppose $r,s>1$ and neither divides the other. Among the pairs in Theorem~\ref{th:pencils} over fields satisfying its hypotheses, the least $n$ with extension set $r\N\cup s\N$ is
\[
   \begin{cases}
      L & v_2(r)=v_2(s),\\
      2L & v_2(r)\ne v_2(s),
   \end{cases}\qquad L=\lcm(r,s).
\]
\end{prop}
\begin{proof}
The two orders in Theorem~\ref{th:pencils} must be exactly $r,s$ in some order, by minimality and incomparability. Both divide $n$. Suppose first $n=L$ is even and write $a=g^A,b=g^B$. The exponents $B-A$ and $A+B$ have the same parity. In the quotient of order $L$, an exponent has full $2$-part in its order precisely when it is odd. At least one of $r,s$ has full $2$-part since their least common multiple is $L$. If their $2$-valuations differ this forces opposite parities, a contradiction. The next possible multiple is $2L$, already achieved.

When the valuations coincide and $L$ is even, $L/r$ and $L/s$ are both odd. Taking $B=(L/r+L/s)/2$ and $A=(L/s-L/r)/2$ gives the desired two exponents at $n=L$. When $L$ is odd take the same halves in $\mathbb Z/L\mathbb Z$, where two is a unit. The fields exist by the same prime choice as before. This proves both bounds.
\end{proof}

\begin{ex}[Two slices over thirteen elements]
Take $q=13$, $n=12$, $r=2$ and $s=3$. The element $g=2$ has order twelve since $2^6=-1$ and $2^4=3$ in this field. The choices $a=2^{-1}=7$, $b=2^5=6$ give $b/a=-1$ of order two and $ab=3$ of order three. Thus there are six cycles of length two and four of length three, with no cycles of length six. The trace-hyperplane example for the very same extension set had almost eighty million cycles of length six. Here the two projected families already account for every component.
\end{ex}

\subsection{Why the characteristic condition matters}

One cannot simply drop the intermediate coefficient hypotheses in Lemma~\ref{lem:mono}. For instance let $Q$ be a prime power and set $n=Q+1$. Over the algebraic closure of $\F_Q$ the roots of $x^{Q+1}=1$ form a projective image of $\PP^1(\F_Q)$. Indeed choose $z\in\F_{Q^2}\setminus\F_Q$ and use
\[
                     x\longmapsto\frac{x-z}{x-z^Q}.
\]
For $x\in\F_Q$ its $Q$th power is its reciprocal, and $\infty$ maps to one. The map is a projectivity, so the $Q+1$ distinct images exhaust the roots. The geometric stabilizer contains a conjugate of $\operatorname{PGL}_2(\F_Q)$ of order $Q(Q^2-1)$, by counting invertible matrices modulo scalars. For $Q\ge3$ this exceeds $2(Q+1)$. The coefficient $\binom{Q+1}2$ vanishes in these characteristics when $Q$ is odd or divisible by four. The full fixed-slice algorithm applies in these exceptional cases without the two-family formula.

\subsection{An additive example in the defining characteristic}

In the previous examples $p$ does not divide $n$. We can also force a successful degree equal to $p$ itself with two slices, by allowing a distinguished point of multiplicity two. Take $q=p^f$, and for $a\in k$ put
\[
           U_a(X,Y)=\operatorname{diag}
              \left(X I_p-Y M_{t^p-t-a},\ Y,\ Y\right).
\]
The two matrices of coefficients give an ordered list in format $2\times(p+2)\times(p+2)$. The polynomial $t^p-t-a$ has derivative $-1$, hence its geometric roots are distinct. The determinant of $U_a$ has those $p$ affine roots each with multiplicity one and the point at infinity with multiplicity two.

\begin{prop}\label{prop:additive}
If $\Tr_{k/\F_p}(a)\ne0$, the comparison of $U_0$ and $U_a$ has extension set $p\N$. Its components give $p-1$ Frobenius cycles of length $p$.
\end{prop}
\begin{proof}
A projectivity preserving the indicated multiplicities must carry infinity to infinity. Hence it is $x\mapsto u x+v$ with $u\ne0$. To carry the roots of $t^p-t$ to the roots of $t^p-t-a$, it must have $v^p-v=a$ and $u\in\F_p^\times$. This follows by taking the images of zero and one, and the conditions suffice for all of $\F_p$. The diagonal argument proving Lemma~\ref{lem:pencilproj} works here with the two repeated diagonal entries, since both pencils split diagonally and the multiplicities agree. Each projectivity again gives exactly one projected component.

By the elementary Artin--Schreier calculation \cite[Tag 09I7]{Stacks}, if $v^p-v=a$ then
\[
          F(v)-v=v^{p^f}-v=\sum_{i=0}^{f-1}a^{p^i}
                      =\Tr_{k/\F_p}(a).
\]
Thus Frobenius acts by a nonzero translation on the $p$ choices for $v$ and fixes every $u$. The translation is a single $p$-cycle. This proves the component counts and therefore the assertion on degrees.
\end{proof}

These pencil constructions give explicit checks of the two most sensitive parts of comparison. The geometric projection is a union of punctured lines whose Frobenius action need not be trivial. A rational point exists exactly when an individual line is fixed. The calculation also shows that the same set of extension degrees can come from markedly different finite actions, even when the two large dimensions are unchanged.

\section{Extension towers and fixed component counts}\label{sec:towers}

We turn to consequences of the component calculation for the full tower $k_j$. One may query a large extension degree without even writing down that field. Several relations among the tables give checks that a bare yes-or-no answer cannot provide. We keep track of the distinction between the period of a permutation, the period of its fixed-point counts, and the period of the existence answer.

\subsection{Changing the ground field in the component table}

Fix a family of lists defined over $k$ and write $c_e(S,T)$ for the cycle counts of Theorem~\ref{th:main}. If the ground field is replaced by $k_s$, Frobenius becomes $F^s$. Denote the new counts by $c_d^{[s]}(S,T)$. The superscript records a change of ground field for the same tensors.

\begin{prop}\label{prop:tower}
The scalar extension from $k$ to $k_s$ has the following effects:
\begin{align}
 c_d^{[s]}(S,T)
   &=\sum_{\substack{e\ge1\\ e/\gcd(e,s)=d}}\gcd(e,s)c_e(S,T),
       \label{eq:restricted}\\
 \cD_{k_s}(S,T)
   &=\bigcup_{c_e(S,T)>0}\frac{e}{\gcd(e,s)}\N .
       \label{eq:restrictedset}
\end{align}
If $m$ is fixed the new integer table and its divisibility-minimal lengths are computable deterministically in polynomial time in the original list data and $\log(1+s)$.
\end{prop}
\begin{proof}
On a cycle of length $e$ the action of $F^s$ is translation by $s$ in $\mathbb Z/e\mathbb Z$. Its orbits are cosets of the subgroup generated by $s$, which has order $e/\gcd(e,s)$. This proves \eqref{eq:restricted}. Also $(k_s)_j=k_{sj}$, so $e\mid sj$ is equivalent to $e/\gcd(e,s)\mid j$. The integers $e$ under consideration are bounded by the size of the geometric component set. Theorem~\ref{th:main}, the Euclidean algorithm and a pairwise divisibility test now give the complexity assertion.
\end{proof}

For the finite \'etale algebra the same fact reads
\[
          k_e\otimes_k k_s
           \simeq \prod_{i=1}^{\gcd(e,s)} k_{\lcm(e,s)}
                  \quad\text{as } k_s\text{-algebras}.
\]
Each field on the right has degree $e/\gcd(e,s)$ over $k_s$. This formula follows by applying the description of finite \'etale algebras to the same restricted orbit. Our algorithm for \eqref{eq:restricted} computes the sizes without producing any of these isomorphisms. For large binary $s$, even the presentation of $k_s$ would violate the stated bit bound.

\begin{ex}
For the two-slice example over $\F_{13}$ one has $c_2=6$, $c_3=4$. After extending by $s=2$, the table becomes $c^{[2]}_1=12$, $c^{[2]}_3=4$. After extending by $s=3$ it becomes $c^{[3]}_1=12$, $c^{[3]}_2=6$. The new existence sets in both cases consist of all degrees. The tables still distinguish the two changes of field.
\end{ex}

\subsection{A generating function of finite degree}

For a pair of lists let $f_j=f_j(S,T)$ count the components of $\Pi_{ST}$ fixed by $F^j$. Define the formal power series over the rationals
\[
                 Z_{ST}(z)=
                    \exp\left(\sum_{j\ge1}\frac{f_j}{j}z^j\right).
\]
This function uses components. The point counts of the transporter variety itself can be much larger. If the set is empty all $f_j$ vanish and the convention is $Z_{ST}=1$.

\begin{prop}\label{prop:zeta}
Put $N=|\Pi_{ST}|$. The reciprocal of $Z_{ST}$ is an integer polynomial of degree $N$ given by
\[
                Q_{ST}(z)=\prod_{e\ge1}(1-z^e)^{c_e(S,T)}.
\]
Its coefficient list can be computed in deterministic polynomial bit time at fixed $m$. The list determines the cycle counts uniquely.
\end{prop}
\begin{proof}
Using $f_j=\sum_{e\mid j}e c_e$ gives
\[
 \sum_{j\ge1}\frac{f_j}{j}z^j
       =\sum_e c_e\sum_{v\ge1}\frac{z^{ev}}{v}
       =-\sum_e c_e\log(1-z^e).
\]
This is an identity of formal series over $\mathbb Q$. The polynomial product follows by exponentiation. The total degree is $\sum_e e c_e=N$. At every intermediate multiplication the sum of absolute values of the coefficients is bounded by $2^{\sum c_e}\le2^N$. Ordinary integer multiplication of polynomials of degrees at most $N$ therefore suffices within a polynomial bit bound. Finally, given $Q_{ST}$, extract the coefficients of $-z Q'_{ST}/Q_{ST}$ through degree $N$ to obtain $f_1,\ldots,f_N$. The recurrence in Section~\ref{sec:count} gives the cycle counts.
\end{proof}

The characteristic-zero coefficients are important. The characteristic polynomial of the $k$-linear Frobenius matrix, after reversal, is the reduction of $Q_{ST}$ modulo $p$, by extending to a geometric permutation basis. A single cycle of length $p$ and $p$ fixed points give the same polynomial modulo $p$. The integer output of \eqref{eq:ideal} separates them. In contrast, discarding the characteristic polynomial and retaining only $\dim\ker(\Phi^j-1)$ for a single $j$ can miss all information about the distinction between fixed points and nontrivial cycles of that power.

\subsection{The two periods and the density of successful degrees}

Assume $N>0$ and let $R$ be the least common multiple of all lengths $e$ with $c_e>0$. The period of the fixed-count sequence $j\mapsto f_j$ is exactly $R$. Indeed $R$ is a period, and $f_j=N$ holds exactly when $R\mid j$. If $r$ is any period the equality $f_{R+r}=f_R$ implies $R\mid r$. In contrast, the existence sequence has least period $L$, the least common multiple of the divisibility-minimal lengths, by Lemma~\ref{lem:period}. One has $L\mid R$, with the convention $L=1$ if degree one works.

For example, in a split trace-hyperplane list compared with itself every permutation component is rational, so $L=R=1$. For a nonsplit trace list compared with itself the identity component is still rational. However, by Proposition~\ref{prop:frame} the action on components is conjugation by the original permutation $\sigma$. Hence $R$ is the order of this inner automorphism of the symmetric group. For $n\ge3$ the center is trivial, so $R$ is the order of $\sigma$ and can be greater than one while $L=1$.

For $E$ the divisibility-minimal lengths, the natural density of successful positive degrees exists. There are two expressions for it:
\begin{equation}\label{eq:density}
 \frac1L\sum_{\substack{a\mid L\\ a\in\cD(S,T)}}\varphi(L/a)
   =\sum_{\varnothing\ne I\subseteq E}
              \frac{(-1)^{|I|+1}}{\lcm_{e\in I}e},
\end{equation}
where $\varphi$ is Euler's totient function. The left expression groups residue classes modulo $L$ by greatest common divisor with $L$. The right expression applies inclusion-exclusion to sets of multiples in one period. Both sums can be large, so we do not infer a polynomial running time for their evaluation from the polynomial bound on the length list. The integers $L,R$ themselves have polynomial bit length, since each is at most the product of the positive cycle lengths counted with repetition and $\sum_e e c_e=N$.

\subsection{Several lists over a common extension}

We record a direct algorithm for simultaneous comparisons when the changes for different pairs are independent. This application is distinct from the shared change studied in Corollary~\ref{cor:quiver}. A product of many independent transporters can have exponentially many components. Even in that case one can test each specified extension degree in polynomial time and describe a family of tuples by the induced partition of the inputs.

Fix $S^{(1)},\ldots,S^{(w)}$ in a common format. Write $f_{i\ell}(j)$ for $f_j(S^{(i)},S^{(\ell)})$ and let $M_j$ be the integer matrix of these counts. Let $\mathcal B_j$ be the partition of the index set by equivalence over $k_j$. For a part $B$ put $g_B=|\Gamma_{S^{(i)}}^{F^j}|$ for any $i\in B$.

\begin{prop}\label{prop:blocks}
All $g_B$ are well defined and positive. After reordering by the parts,
\[
                 M_j=\bigoplus_{B\in\mathcal B_j}
                               g_B\,\mathbf 1_B\mathbf 1_B^{\mathsf T},
\]
where $\mathbf 1_B$ is an all-ones column of length $|B|$. Thus $M_j$ has rank $|\mathcal B_j|$ over $\mathbb Q$ and is positive semidefinite over $\mathbb R$. If $s$ is a multiple of $j$, the partition at $s$ coarsens the partition at $j$ and $f_{i\ell}(s)\ge f_{i\ell}(j)$ for each pair.
\end{prop}
\begin{proof}
If $i,\ell$ lie in the same part, choose an $F^j$-fixed component of their transporter by Lemma~\ref{lem:torsor}. Left and right multiplication identify its entire fixed set with each of the two fixed stabilizer component groups. This gives $f_{i\ell}(j)=f_{ii}(j)=f_{\ell\ell}(j)>0$. Otherwise $f_{i\ell}(j)=0$. The direct sum and the rank assertion follow. Any fixed point of $F^j$ is fixed by $F^s$ for $j\mid s$, proving both monotonicity claims.
\end{proof}

In particular, the computation of $\mathcal B_j$ and all its weights requires only the pair tables. These are computed once for all $j$. The assertions on rank and block weights are consistency constraints on the cycle counts computed independently for the pairs.

If instead independent comparisons are required for a collection of pairs, the fixed-point counts for the product multiply. For two cycles of lengths $a,b$ paired under simultaneous Frobenius, the product has $\gcd(a,b)$ cycles of length $\lcm(a,b)$. Indeed each pair has period exactly the least common multiple, and the total number of pairs is $ab$. For boundedly many factors this gives the entire product table in polynomial time at fixed $m$. For unboundedly many factors we retain the factor tables separately. Evaluating $f_j$ for the product still uses polynomial time, including integer arithmetic, as the sum of the bit lengths of the individual counts bounds the bit length of a nonzero product up to an additive constant.

\subsection{A restriction on coprime minimal degrees}

A general result on cocycles gives a numerical obstruction independent of the matrix presentation. We include the translation of the hypotheses into our notation, since equality of two selected powers alone is insufficient for its conclusion.

\begin{prop}\label{prop:coprimesize}
If $r,s>1$ are two distinct coprime divisibility-minimal degrees of $\cD(S,T)$, then $|\Gamma_S|$ is a multiple of $rs$ greater than $rs$. If $rs\equiv2\bmod 4$, it is a multiple of $2rs$.
\end{prop}
\begin{proof}
The geometric transporter is nonempty. Set $G=\Gamma_S$ and let $\alpha$ be its Frobenius automorphism. Choose an origin $x$ of the right torsor $\Pi_{ST}$. Write $F(x)=xa$ with $a\in G$. For $j>0$, put $a_j=a\,\alpha(a)\cdots\alpha^{j-1}(a)$. The equality $F^j(xb)=xb$ holds exactly when
\[
                         a_j=b\alpha^j(b)^{-1}.
\]
Equivalently, the cocycles represented by $a_j$ and $1$ for the action generated by $\alpha^j$ are cohomologous. These are continuous cocycles for the procyclic Galois group, since the image of a generator in $G\rtimes\langle\alpha\rangle$ has finite order. Thus the two original cocycles represented by $a$ and $1$ become cohomologous in degrees $r$ and $s$ and remain distinct over every proper divisor of either. The assertion is precisely the conclusion of Goldstein, Guralnick, Howe and Zieve \cite[Theorem 6.1]{GGHZ} under these hypotheses.
\end{proof}

For the two-slice construction with coprime $r,s>1$ both odd, Proposition~\ref{prop:parity} permits $n=rs$ and $|\Gamma_S|=2rs$. This attains the smallest order allowed by Proposition~\ref{prop:coprimesize}. If exactly one degree is even the construction there gives $n=2rs$ and $|\Gamma_S|=4rs$. We do not infer optimality among all tensors from the parity calculation for that subfamily.

\section{Effective bounds and algorithms}\label{sec:effective}

The argument uses large polynomial spaces, so it is useful to separate the degree of the equations describing the slice projection from the degree used internally to compute the algebra. The former already gives a bound on the smallest extension that can work. This section gives explicit conservative bounds and a description in terms of finite arrays. These bounds concern dense systems and are not proposed as practical choices of memory allocation.

\subsection{A bound on the smallest extension}

Put
\[
              M=2+a^2+b^2+m+mab,\qquad T=8M^9 .
\]
For positive matrix dimensions the Hom equation matrices have fewer than $M$ rows and columns, and $R<M$. We choose canonical coefficient lists by allowing zero coefficients. The exponents of $t,s$ in a compression of size at most $M$ are each between zero and $M^3$, so at most $(M^3+1)^2$ coefficients occur. The same individual bounds hold in the kernel formula \eqref{eq:kernel}: every term in the second summand has at most $r$ entries each from $U$ and $V$, including the exterior factors. Thus all the generators in one direction can be listed by at most
\[
                       M(M^3+1)^2\le4M^7
\]
columns, with each entry of parameter degree at most $M$. Zero rank calls for only an identity matrix. There is no need to enumerate subsets of these columns of a given rank.

It follows that $C(P)$ has at most $4M^7$ columns and $4M^8$ rows and degree at most $2M$. All three applications of the rank test have matrix dimensions bounded by $T$, so we may uniformly bound the number of coefficients of a test by $4T^6$ and their parameter degrees by $2MT$. This estimate allows the two tests on each Hom matrix and the final test on $C$. The individual determinant $\det P$ has degree $m<M$. If a required rank is impossible we can terminate or use a singleton zero list.

\begin{prop}\label{prop:degreebound}
The comparison scheme $X$ in Proposition~\ref{prop:reduction} can be defined by at most $8T^6+1$ equations of degrees at most $32T^6$. In particular the number of geometric connected components and every occurring cycle length are at most
\begin{equation}\label{eq:extensionbound}
                         (1+32T^6)^{m^2+2}.
\end{equation}
If geometric equivalence holds, there is a finite extension of degree at most \eqref{eq:extensionbound} witnessing it.
\end{prop}
\begin{proof}
The two vanishing lists require at most $8T^6$ equations. Each nonzero list is represented by a polynomial of total degree at most $2MT+4T^6$, including its degree in the encoding variable. There are four lists. The product and the inverse variable contribute total degree at most $4(2MT+4T^6)+1\le32T^6$. This proves the presentation bound. Apply \eqref{eq:delta} in $m^2+2$ variables. Every connected component contains at least one irreducible component and each irreducible component has degree at least one. The extension assertion follows from \eqref{eq:profile}. In the zero-dimensional matrix cases the comparison is automatic and the same numerical bound suffices.
\end{proof}

The bound is independent of the characteristic and of the chosen finite extension of the prime field. It does not require the ideal-membership bound. In particular, even a different algorithm for extracting connected components could use the same a priori bound on their number. The unit test of Section~\ref{sec:algebra} can itself decide geometric equivalence without extracting the component table.

\subsection{A representation for bounded classes}

We describe the coefficient arrays and linear systems used in the algebra procedure. A representative is stored as a vector indexed by the monomials of total degree at most the indicated bound, in a fixed order such as graded lexicographic order. No term ordering property is required. For a polynomial list $w=(w_1,\ldots,w_\ell)$ and generators $f_i$, write
\[
 \operatorname{Rel}(w;I)=
       \left\{c\in k^\ell:\sum_\nu c_\nu w_\nu\in I\right\}.
\]
If $D$ bounds the input degrees, set $H=H_h(D)$. Make a matrix with two blocks. The first block has the coefficient vectors of all $w_\nu$ in degree at most $H$. The second has columns indexed by $(i,\alpha)$, each the coefficient vector of $-x^\alpha f_i$ for $|\alpha|\le H-\deg f_i$. Zero generators are omitted. Then
\[
 \operatorname{Rel}(w;I)
     =\text{projection to the first $\ell$ entries of the matrix kernel}.
\]
Project a kernel basis and select an independent subfamily by elimination. The matrix has at most
\[
         \binom{H+h}{h}\quad\text{rows and}\quad
               \ell+s\binom{H+h}{h}\quad\text{columns}
\]
for $s$ ideal generators. This accounts for both the number of input equations and the cost of linear elimination.

From this operation we obtain three useful primitives.
\begin{description}
\item[Independent images.] Given the relation subspace, select a basis of $k^\ell/\operatorname{Rel}(w;I)$ from the standard unit vectors by elimination. The corresponding input polynomials have classes forming a basis of the image span.
\item[Coordinates.] If the classes of $w_i$ are independent and a class $v$ lies in their span, find a relation on $(w_1,\ldots,w_\ell,v)$ with last coefficient $-1$. The first coefficients give the unique coordinates of $v$. If no relation with this last entry exists, $v$ is outside the span.
\item[Filtered constraints.] Suppose $M$ is a $k$-linear operator from a coefficient vector into one or more lists of polynomials. Compute the subspace of inputs for which every output lies in $I$ by composing with the quotient projections on coefficient spaces obtained from the relation procedure. This applies in particular to taking all partial derivatives of a bounded representative.
\end{description}
A span test for a product of two representatives uses their actual degree sum in the relation bound. Truncating a product to the degree used to store the inputs could change the class. The resulting coordinates, once established by the larger test, return it to the chosen basis.

\subsection{Component algorithm in finite steps}

The following outline specifies the tests of stability. Step numbers are local to the algorithm. We use $s$ here for the number of original equations and $w$ for the dimension of the current subspace.

\begin{enumerate}
\item Test $1\in I$ by the relation procedure. If true return the zero table and the empty cycle list. Otherwise compute the bounds $\Delta,E,N,B$ of \eqref{eq:delta} and \eqref{eq:bounds}. Select independent image representatives of all monomials through degree $B$, giving a list $U$.
\item If $p\le B\Delta$, construct the relation space on the concatenated lists
\[
            (u_1^p,\ldots,u_w^p,u_1,\ldots,u_w).
\]
Project it to its first $w$ coordinates. Apply inverse Frobenius to a basis of this projection and use the resulting rows as coefficients of new representatives in the previous $U$. Stop when the dimension does not drop, otherwise repeat with the new list. The output is a basis of $V$.
\item If $p>B\Delta$, instead impose \eqref{eq:partials} on the full list of ambient monomials through degree $B$. Form the polynomials of a kernel basis and select independent images from these. The output is a basis of $V$.
\item Initialize $D_0$ with the representative one. Given $D_i$, append all products of its current basis with the basis of $V$. Select independent images, retaining the old basis first. Stop when the dimension does not increase. Compute the multiplication and unit tables in the resulting basis of $D$.
\item In that table compute the matrix $F_D$ of $q$th powering by repeated squaring. Starting from all of $D$, replace the current subspace by its image under $F_D$ until its dimension ceases decreasing. Restrict multiplication and $F_D$ to the resulting basis, and retain its representatives in the original polynomial ring.
\item In the stable algebra, let $C$ be the restricted matrix and $B_i$ the multiplication matrices for its basis elements. For each $j$ up to the dimension $n$, compute
\[
        f_j=n-\rk\begin{pmatrix}
                B_1(C^j-I)&\cdots&B_n(C^j-I)
              \end{pmatrix}.
\]
The columns span exactly the ideal of \eqref{eq:ideal}. Recover $c_j$ by the integer recurrence of Section~\ref{sec:count}.
\end{enumerate}

In step 2 all equalities are tested in the original $R$, so representatives of degree $B$ suffice between iterations even when $pB$ is much larger. In step 4 equality of dimensions is conclusive because the spaces increase and contain one. In step 5 the images form a descending chain, and equality once gives equality thereafter. Step 6 is ordinary matrix rank over $k$, followed by integer subtraction and division outside $k$. This explicit distinction is needed even when the characteristic is two.

\subsection{Where degree growth stops}

Here are bounds on all the spaces needed after the first relation computation. Let
\[
      W_B=\binom{B+h}{h},\quad
      L=1+H_{h+1}(d+B\Delta+1),\quad
      M_B=\binom{B W_B\Delta L+h}{h}.
\]
Then $w\le W_B$ in the first stage and $\dim D\le M_B$ in the second. Each rank test in the first stage can use the uniform degree input
\[
              D_1=\max(d,B^2\Delta)
\]
to $H_h$. In the second stage the products for the multiplication table can use
\[
              D_2=\max(d,2B(M_B+1)).
\]
These are bounds on input degrees to the computation of polynomial relations. The degree limit when coefficient vectors for certificates are built is $H_h(D_1)$ or $H_h(D_2)$. In particular no iteration applies $H_h$ to the output bound of the previous iteration. Doing so for an unbounded number of steps would not establish a polynomial algorithm.

There are at most $W_B+1$ rounds in the small-characteristic branch and $M_B+1$ in the algebra-generation stage. The list of products in one generation round has length at most $M_B W_B$, apart from the previous basis. Powering in step 5 uses $O(\log q)$ multiplications for each basis element. Once this matrix has been computed, the iteration itself needs only matrix operations of size $\dim D$. The final dimension is at most $\Delta$, so the last loop needs at most $\Delta$ tests. Every displayed bound is a polynomial in $1+d$ at fixed $h$. Gaussian elimination over the given power basis has bit cost polynomial in the dimensions and $\log q$. This verifies a uniform bit bound including the branch in which the characteristic exceeds the storage bound for writing down a polynomial of degree $p$.

\subsection{Two computations in small quotient rings}

It is informative to see the difference between stable preimages and stable images on very small rings. Consider
\[
                 R_1=\F_2[x,y]/(x^2).
\]
A general element is $a(y)+xb(y)$. Its square is $a(y)^2$, and its later powers are $a(y)^{2^i}$. For a cap $B\ge1$ the bounded subspace consists of all such $a,b$ with $\deg a\le B,\deg b\le B-1$. Iterating the preimage test gives
\[
        W_i=\{a(y)+xb(y):\deg a\le\lfloor B/2^i\rfloor,\
                                      \deg b\le B-1\}.
\]
This follows by induction since only the first summand survives squaring. The terminal space still contains all the indicated $xb(y)$. Their products vanish, so this space is already the finite algebra $D$. Its stable image under squaring is just $\F_2$. The intermediate space can therefore grow with the degree cap even for one reduced component.

For the derivative branch take an odd prime $p$ and
\[
                  R_2=\F_p[x]/\bigl(x^2(x-1)^2\bigr).
\]
A representative of degree below four of an idempotent with prescribed values $0,1$ is $v=3x^2-2x^3$. Its derivative $6x-6x^2$ is generally not in the displayed ideal, although $v$ is an idempotent modulo that ideal. The higher representative
\[
                    w=10x^3-15x^4+6x^5
\]
has $w'=30x^2(x-1)^2$ and the same idempotent class. Indeed $w$ is divisible by $x^3$, and $w-1$ is divisible by $(x-1)^3$, as is verified by expansion. Their difference is divisible by $x^2(x-1)^2$. In characteristic greater than five the first representative fails the ambient derivative test and the second passes it. This is why the proof of Lemma~\ref{lem:lifts} builds representatives with one extra order of vanishing at each endpoint.

The two rings illustrate different failure modes. In the first, bounded Frobenius iteration alone retains nilpotents. In the second, a projection to low-degree normal forms before imposing ambient derivative constraints can remove necessary representatives. Neither phenomenon changes the geometric component count.

\section{Removing redundant coordinates}\label{sec:support}

A fixed number of listed matrices is stronger than necessary. For unrestricted slice changes we can replace it by the dimension of their linear span. Preserving the extension set under this operation is straightforward. Preserving the entire component group with its Frobenius action requires checking what happens to the unused directions.

\subsection{Dropping redundant slices}

Let $S$ have $m$ slices and put
\[
               r_S=\dim_k\langle S_1,\ldots,S_m\rangle.
\]
Compute this rank by arranging the vectorized slices as the rows of a matrix. It is invariant under the action in \eqref{eq:action} and under scalar extension. Hence differing ranks give the empty transporter. Assume $r_S=r_T=r$. By independent changes in $\G_m(k)$ for the two lists we can write them as
\[
                  S=(S^\flat,0),\qquad T=(T^\flat,0),
\]
with their first $r$ matrices independent. Replacing the lists in this way transports the comparison scheme by left and right multiplication by rational group elements. It therefore respects all Frobenius data. If several lists are compared, make one choice of normalizing change per object so that compositions remain compatible.

\begin{prop}\label{prop:redundant}
In these coordinates there is an isomorphism of varieties over $k$
\begin{equation}\label{eq:redundant}
    \cT(S,T)\simeq
           \cT(S^\flat,T^\flat)\times
           \A^{r(m-r)}\times\G_{m-r}.
\end{equation}
The induced map on components agrees with multiplication and inversion of composable transporters after the normalization just described. In particular algebraic group components and all extension-degree comparisons can be computed using the reduced slice bound $r$.
\end{prop}
\begin{proof}
Write $P$ in blocks for $r+(m-r)$. The last $m-r$ output equations give zero linear combinations of the independent source matrices, since the row and column changes are invertible. Thus the lower-left block of $P$ vanishes. This implication holds also over arbitrary $k$-algebras because the independent matrices admit coordinate-extracting functionals over $k$. Conversely the upper-right block of $P$ is unrestricted, since it only multiplies zero slices. The two diagonal blocks have to be invertible, and the first participates in precisely the comparison of the reduced lists. This gives \eqref{eq:redundant} by coordinate projections and block assembly. In a product of two such upper block triangular matrices the first diagonal block of the product is the product of those blocks. Inversion also respects the first diagonal block. The extra factors are geometrically connected, proving the assertion on components.
\end{proof}

At $r=0$ the reduced list is empty and the comparison is the whole product of the two remaining general linear groups. One can take $\G_0$ to be the trivial group throughout. The formula also gives the precise number of lifts of any reduced rational witness over a field of cardinality $Q$:
\[
                 Q^{r(m-r)}
                    \prod_{i=0}^{m-r-1}(Q^{m-r}-Q^i).
\]
The product counts ordered bases, with the empty product equal to one. Thus redundant slices can change the number of rational matrices by a large factor without changing a single component.

\subsection{Reducing all three modes}

The same reasoning works in all three modes. To state it invariantly, view a tensor as $u\in V_1\otimes V_2\otimes V_3$ with independent general linear actions. Replacing the second space of the earlier convention by its dual merely composes its acting group with inverse transpose, an automorphism of varieties and groups over $k$. Define $U_i(u)$ to be the span in $V_i$ of contractions of $u$ by linear forms on the other two factors. Write $r_i=\dim U_i(u)$ and $n_i=\dim V_i$.

For later use we justify the minimality of these spaces. Complete bases of the $U_i$ to bases of the $V_i$. A coefficient whose $i$th index is outside the basis of $U_i$ would give, by contracting against the two corresponding dual basis vectors, an image vector with a coordinate outside $U_i$. Hence all such coefficients vanish. This proves
\[
                       u\in U_1(u)\otimes U_2(u)\otimes U_3(u).
\]
If a tensor belongs to a product of smaller subspaces, its contractions lie in those subspaces, proving minimality. Formation of $U_i$ commutes with field extensions because it is a matrix image computation. It is equivariant under the three basis changes because the induced changes of the other two dual spaces are surjective.

\begin{cor}\label{cor:support}
For every fixed $r_*$ the comparison, cycle counts and component group operations are deterministically polynomial-time computable on dense tensors for which at least one mode has contraction rank at most $r_*$. The original three mode dimensions may all vary. For geometric equivalence the two tensors must have identical triples of contraction ranks. With $u^\flat,v^\flat$ their restrictions to the respective contraction spaces, the transporter is isomorphic over $k$ in adapted bases to
\[
          \cT(u^\flat,v^\flat)\times
             \prod_{i=1}^3\bigl(\A^{r_i(n_i-r_i)}
                                             \times\G_{n_i-r_i}\bigr).
\]
\end{cor}
\begin{proof}
Each transporter carries the source contraction spaces to the target contraction spaces, by equivariance. In adapted bases its three matrices are upper block triangular. The restrictions to the first blocks must carry the reduced tensor to its target. Conversely arbitrary upper-right blocks and invertible complementary diagonal blocks give a transporter whenever those restrictions work. The isomorphism follows as above. Reorder the three modes simultaneously on both inputs for purposes of the algorithm to put a bounded one in the slice position. This is a change in notation on both sides, with no additional permissible mode permutations. For a family with different rank triples treat the disjoint parts separately, since there are no comparisons between them.
\end{proof}

The reduction is specific to the ordinary general linear action, which extends arbitrary isomorphisms of subspaces. A fixed form on an ambient space or a prescribed relation among determinants can couple the restricted changes with the complementary ones. For instance a zero-dimensional complement leaves no freedom for a determinant correction. Such hypotheses are outside Corollary~\ref{cor:support}.

\subsection{One-dimensional support}

As a check on the comparison theorem, suppose $r_S=r_T=1$. Reduce to one matrix on each side. Over any field the two matrices are strictly equivalent precisely when their ordinary ranks agree, by row and column reduction to an identity block and zeros. If the ranks agree, every scalar slice change can be absorbed into the row change. The projected transporter for the reduced lists is therefore $\G_1$. Lemma~\ref{lem:projection} gives one geometric component, necessarily fixed, and \eqref{eq:redundant} gives the same answer in the ambient list. If the ranks differ there are no geometric points.

Together with the two-slice construction this yields a boundary independent of the other two dimensions. Under the general linear action, with the finite field allowed to vary, two is the least possible contraction rank in the smallest mode for an example with two incomparable minimal successful degrees. Indeed the one-dimensional argument excludes any smaller positive rank, and the zero tensor has no such comparison. For prescribed incomparable $r,s$, Theorem~\ref{th:pencils} gives two independent slices, since multiplication by $t$ in a degree-$n$ power basis with $n\ge3$ is nonscalar. Both other contraction ranks are full, by the presence of an identity slice. This proves the attainment assertion.

\subsection{The dependence on the slice count}

For any $n\ge3$, the split trace-hyperplane example in Section~\ref{sec:realize} has all $n!$ components rational. Its multiplication list is independent because multiplication on a unital algebra is faithful. Consequently a full component algebra table can have factorial dimension when the slice rank grows, even though the comparison decision for two identical inputs is immediate. This is an output-size obstruction for the particular finite-algebra output. It does not give a running-time lower bound for computing a short description of the cycle lengths or for deciding unrestricted tensor isomorphism.

\paragraph{Scope.}
The comparison method uses a constant number of parameters and connected strict stabilizers. Improving the dependence on the slice count, producing deterministic rational witnesses, and controlling disconnected strict stabilizers require additional arguments. Our extremal results apply within a fixed family of pencils. Determining the smallest tensor format for a given set of degrees remains a separate question.

\paragraph{Disclosure.}
Generative AI was used extensively in the research, derivation of arguments, literature search, drafting and checking of this manuscript. The proofs are mathematical arguments. No proof-assistant certification or independent human verification is asserted.

\end{document}